\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Fractional Chromatic Numbers of Planar and Algebraic Unit-Distance Graphs: Valuation-Coset Ceilings, Small-Order Obstructions, Compact Witnesses, and Spindle Collapse Barriers},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05C15, 05C72, 52C10, 11E95, 68V20},
  pdfkeywords={Hadwiger--Nelson problem, fractional chromatic number, unit-distance graphs, p-adic colorings, Moser spindle, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\newcommand{\hcstoprule}{\toprule}
\newcommand{\hcsbottomrule}{\bottomrule}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{c5_chi_f}{5/2}{%
  \ifstrequal{#1}{c5_edges}{5}{%
  \ifstrequal{#1}{c5_verts}{5}{%
  \ifstrequal{#1}{canon_3col}{273}{%
  \ifstrequal{#1}{canon_7}{6}{%
  \ifstrequal{#1}{canon_7_lp}{3}{%
  \ifstrequal{#1}{canon_8}{39}{%
  \ifstrequal{#1}{canon_8_lp}{9}{%
  \ifstrequal{#1}{canon_9}{331}{%
  \ifstrequal{#1}{canon_9_lp}{91}{%
  \ifstrequal{#1}{canon_lp}{103}{%
  \ifstrequal{#1}{canon_tot}{376}{%
  \ifstrequal{#1}{fp_11_alpha}{28}{%
  \ifstrequal{#1}{fp_11_chi_f}{121/28}{%
  \ifstrequal{#1}{fp_11_cs_alpha}{34}{%
  \ifstrequal{#1}{fp_11_cs_den}{42,934,994,089}{%
  \ifstrequal{#1}{fp_11_cs_lb}{121/34}{%
  \ifstrequal{#1}{fp_11_verts}{121}{%
  \ifstrequal{#1}{fp_19_cs_alpha}{99}{%
  \ifstrequal{#1}{fp_19_cs_den}{42,095,672,152}{%
  \ifstrequal{#1}{fp_19_cs_f0}{11,611,950,720}{%
  \ifstrequal{#1}{fp_19_cs_kernel}{100000,\allowbreak 8647,\allowbreak -885,\allowbreak 140,\allowbreak 433,\allowbreak 254,\allowbreak -235,\allowbreak -541,\allowbreak -728,\allowbreak -7,\allowbreak -121,\allowbreak 737,\allowbreak -31,\allowbreak -1039,\allowbreak 260,\allowbreak -785,\allowbreak -966,\allowbreak -497,\allowbreak 626}{%
  \ifstrequal{#1}{fp_19_cs_mnon}{76,968}{%
  \ifstrequal{#1}{fp_19_cs_sg}{205,240}{%
  \ifstrequal{#1}{fp_19_indep}{76}{%
  \ifstrequal{#1}{fp_19_lb}{361/99}{%
  \ifstrequal{#1}{fp_19_ub}{19/4}{%
  \ifstrequal{#1}{fp_19_verts}{361}{%
  \ifstrequal{#1}{fp_23_cs_alpha}{131}{%
  \ifstrequal{#1}{fp_23_cs_den}{46,197,535,618}{%
  \ifstrequal{#1}{fp_23_cs_lb}{529/131}{%
  \ifstrequal{#1}{fp_23_verts}{529}{%
  \ifstrequal{#1}{fp_31_cs_alpha}{240}{%
  \ifstrequal{#1}{fp_31_cs_den}{44,546,390,044}{%
  \ifstrequal{#1}{fp_31_cs_lb}{961/240}{%
  \ifstrequal{#1}{fp_31_verts}{961}{%
  \ifstrequal{#1}{fp_3_alpha}{3}{%
  \ifstrequal{#1}{fp_3_chi_f}{3}{%
  \ifstrequal{#1}{fp_3_verts}{9}{%
  \ifstrequal{#1}{fp_7_alpha}{14}{%
  \ifstrequal{#1}{fp_7_chi_f}{7/2}{%
  \ifstrequal{#1}{fp_7_verts}{49}{%
  \ifstrequal{#1}{fu57_comb_chi_f}{7/2}{%
  \ifstrequal{#1}{fu57_comb_edges}{114}{%
  \ifstrequal{#1}{fu57_delta_cross}{47/774}{%
  \ifstrequal{#1}{fu57_delta_cross_lo}{0.0607}{%
  \ifstrequal{#1}{fu57_delta_geom}{5/43}{%
  \ifstrequal{#1}{fu57_delta_geom_lo}{0.1162}{%
  \ifstrequal{#1}{fu57_in_chi_f}{311/86}{%
  \ifstrequal{#1}{fu57_in_chi_f_lo}{3.6162}{%
  \ifstrequal{#1}{fu57_in_edges}{198}{%
  \ifstrequal{#1}{fu57_out_chi_f}{32/9}{%
  \ifstrequal{#1}{fu57_out_edges}{198}{%
  \ifstrequal{#1}{fu57_par_chi_f}{32/9}{%
  \ifstrequal{#1}{fu57_par_edges}{177}{%
  \ifstrequal{#1}{fu57_verts}{57}{%
  \ifstrequal{#1}{g10_alpha}{4}{%
  \ifstrequal{#1}{g10_chi_f}{10/3}{%
  \ifstrequal{#1}{g10_edges}{18}{%
  \ifstrequal{#1}{g10_verts}{10}{%
  \ifstrequal{#1}{g23_chi_f}{25/7}{%
  \ifstrequal{#1}{g23_chi_f_lo}{3.5714}{%
  \ifstrequal{#1}{g23_edges}{60}{%
  \ifstrequal{#1}{g23_verts}{23}{%
  \ifstrequal{#1}{g26_chi_f}{39/11}{%
  \ifstrequal{#1}{g26_chi_f_lo}{3.5454}{%
  \ifstrequal{#1}{g26_edges}{68}{%
  \ifstrequal{#1}{g26_verts}{26}{%
  \ifstrequal{#1}{g27_alpha}{14}{%
  \ifstrequal{#1}{g27_chi_f}{3}{%
  \ifstrequal{#1}{g27_edges}{49}{%
  \ifstrequal{#1}{g27_verts}{27}{%
  \ifstrequal{#1}{g63_edges}{216}{%
  \ifstrequal{#1}{g63_verts}{63}{%
  \ifstrequal{#1}{g63_zero_count}{6}{%
  \ifstrequal{#1}{g69_alpha_w}{110}{%
  \ifstrequal{#1}{g69_chi_f}{202/55}{%
  \ifstrequal{#1}{g69_chi_f_lo}{3.6727}{%
  \ifstrequal{#1}{g69_edges}{246}{%
  \ifstrequal{#1}{g69_verts}{69}{%
  \ifstrequal{#1}{g69_w_sum}{404}{%
  \ifstrequal{#1}{g8star_chi_f}{4}{%
  \ifstrequal{#1}{g8star_edges}{16}{%
  \ifstrequal{#1}{g9star_chi_f}{11/3}{%
  \ifstrequal{#1}{g9star_edges}{18}{%
  \ifstrequal{#1}{hex1_caps}{6}{%
  \ifstrequal{#1}{hex1_core}{7}{%
  \ifstrequal{#1}{hex1_verts}{25}{%
  \ifstrequal{#1}{hex2_caps}{30}{%
  \ifstrequal{#1}{hex2_core}{19}{%
  \ifstrequal{#1}{hex2_verts}{109}{%
  \ifstrequal{#1}{k3_chi_f}{3}{%
  \ifstrequal{#1}{k3_edges}{3}{%
  \ifstrequal{#1}{k3_verts}{3}{%
  \ifstrequal{#1}{m2_abs_edges}{17}{%
  \ifstrequal{#1}{m2_abs_verts}{10}{%
  \ifstrequal{#1}{m2_chi_f}{7/2}{%
  \ifstrequal{#1}{m2_edges}{17}{%
  \ifstrequal{#1}{m2_verts}{10}{%
  \ifstrequal{#1}{m3_abs_edges}{23}{%
  \ifstrequal{#1}{m3_abs_verts}{13}{%
  \ifstrequal{#1}{m4_abs_edges}{29}{%
  \ifstrequal{#1}{m4_abs_verts}{16}{%
  \ifstrequal{#1}{m7_chi_f}{7/2}{%
  \ifstrequal{#1}{m7_edges}{11}{%
  \ifstrequal{#1}{m7_verts}{7}{%
  \ifstrequal{#1}{p_11}{11}{%
  \ifstrequal{#1}{p_19}{19}{%
  \ifstrequal{#1}{p_23}{23}{%
  \ifstrequal{#1}{p_31}{31}{%
  \ifstrequal{#1}{q10_alpha}{98}{%
  \ifstrequal{#1}{q10_chi_f}{7/2}{%
  \ifstrequal{#1}{q10_verts}{343}{%
  \ifstrequal{#1}{q_sqrt11_gap}{1}{%
  \ifstrequal{#1}{t15t_a2}{49}{%
  \ifstrequal{#1}{t15t_denom}{127}{%
  \ifstrequal{#1}{t15t_ub}{459/127}{%
  \ifstrequal{#1}{t15t_ub_hi}{3.6142}{%
  \ifstrequal{#1}{t15t_verts}{2250}{%
  \ifstrequal{#1}{t21t_a2}{100}{%
  \ifstrequal{#1}{t21t_denom}{241}{%
  \ifstrequal{#1}{t21t_ub}{864/241}{%
  \ifstrequal{#1}{t21t_ub_hi}{3.5851}{%
  \ifstrequal{#1}{t21t_verts}{4410}{%
  \ifstrequal{#1}{t3t_chi_f}{15/4}{%
  \ifstrequal{#1}{t3t_edges}{189}{%
  \ifstrequal{#1}{t3t_verts}{90}{%
  \ifstrequal{#1}{t4t_alpha_core}{4}{%
  \ifstrequal{#1}{t4t_chi_f}{4}{%
  \ifstrequal{#1}{t4t_edges}{336}{%
  \ifstrequal{#1}{t4t_verts}{160}{%
  \ifstrequal{#1}{t5t_alpha_core}{7}{%
  \ifstrequal{#1}{t5t_chi_f}{25/7}{%
  \ifstrequal{#1}{t5t_denom}{7}{%
  \ifstrequal{#1}{t5t_edges}{525}{%
  \ifstrequal{#1}{t5t_sets}{25}{%
  \ifstrequal{#1}{t5t_verts}{250}{%
  \ifstrequal{#1}{t9t_a2}{16}{%
  \ifstrequal{#1}{t9t_denom}{49}{%
  \ifstrequal{#1}{t9t_sets}{84}{%
  \ifstrequal{#1}{t9t_ub}{180/49}{%
  \ifstrequal{#1}{t9t_ub_hi}{3.6735}{%
  \ifstrequal{#1}{t9t_verts}{810}{%
  \ifstrequal{#1}{two_circle_n_max}{11}{%
  \ifstrequal{#1}{weil_first_p4}{43}{%
  \ifstrequal{#1}{weil_p_min}{34}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{c5_edges}{five}{%
  \ifstrequal{#1}{c5_verts}{five}{%
  \ifstrequal{#1}{canon_3col}{two hundred seventy-three}{%
  \ifstrequal{#1}{canon_7}{six}{%
  \ifstrequal{#1}{canon_7_lp}{three}{%
  \ifstrequal{#1}{canon_8}{thirty-nine}{%
  \ifstrequal{#1}{canon_8_lp}{nine}{%
  \ifstrequal{#1}{canon_9}{three hundred thirty-one}{%
  \ifstrequal{#1}{canon_9_lp}{ninety-one}{%
  \ifstrequal{#1}{canon_lp}{one hundred three}{%
  \ifstrequal{#1}{canon_tot}{three hundred seventy-six}{%
  \ifstrequal{#1}{fp_11_alpha}{twenty-eight}{%
  \ifstrequal{#1}{fp_11_cs_alpha}{thirty-four}{%
  \ifstrequal{#1}{fp_11_verts}{one hundred twenty-one}{%
  \ifstrequal{#1}{fp_19_cs_alpha}{ninety-nine}{%
  \ifstrequal{#1}{fp_19_indep}{seventy-six}{%
  \ifstrequal{#1}{fp_19_verts}{three hundred sixty-one}{%
  \ifstrequal{#1}{fp_23_cs_alpha}{one hundred thirty-one}{%
  \ifstrequal{#1}{fp_23_verts}{five hundred twenty-nine}{%
  \ifstrequal{#1}{fp_31_cs_alpha}{two hundred forty}{%
  \ifstrequal{#1}{fp_31_verts}{nine hundred sixty-one}{%
  \ifstrequal{#1}{fp_3_alpha}{three}{%
  \ifstrequal{#1}{fp_3_verts}{nine}{%
  \ifstrequal{#1}{fp_7_alpha}{fourteen}{%
  \ifstrequal{#1}{fp_7_verts}{forty-nine}{%
  \ifstrequal{#1}{fu57_comb_edges}{one hundred fourteen}{%
  \ifstrequal{#1}{fu57_in_edges}{one hundred ninety-eight}{%
  \ifstrequal{#1}{fu57_out_edges}{one hundred ninety-eight}{%
  \ifstrequal{#1}{fu57_par_edges}{one hundred seventy-seven}{%
  \ifstrequal{#1}{fu57_verts}{fifty-seven}{%
  \ifstrequal{#1}{g10_alpha}{four}{%
  \ifstrequal{#1}{g10_edges}{eighteen}{%
  \ifstrequal{#1}{g10_verts}{ten}{%
  \ifstrequal{#1}{g23_edges}{sixty}{%
  \ifstrequal{#1}{g23_verts}{twenty-three}{%
  \ifstrequal{#1}{g26_edges}{sixty-eight}{%
  \ifstrequal{#1}{g26_verts}{twenty-six}{%
  \ifstrequal{#1}{g27_alpha}{fourteen}{%
  \ifstrequal{#1}{g27_edges}{forty-nine}{%
  \ifstrequal{#1}{g27_verts}{twenty-seven}{%
  \ifstrequal{#1}{g63_edges}{two hundred sixteen}{%
  \ifstrequal{#1}{g63_verts}{sixty-three}{%
  \ifstrequal{#1}{g63_zero_count}{six}{%
  \ifstrequal{#1}{g69_alpha_w}{one hundred ten}{%
  \ifstrequal{#1}{g69_edges}{two hundred forty-six}{%
  \ifstrequal{#1}{g69_verts}{sixty-nine}{%
  \ifstrequal{#1}{g69_w_sum}{four hundred four}{%
  \ifstrequal{#1}{g8star_edges}{sixteen}{%
  \ifstrequal{#1}{g9star_edges}{eighteen}{%
  \ifstrequal{#1}{hex1_caps}{six}{%
  \ifstrequal{#1}{hex1_core}{seven}{%
  \ifstrequal{#1}{hex1_verts}{twenty-five}{%
  \ifstrequal{#1}{hex2_caps}{thirty}{%
  \ifstrequal{#1}{hex2_core}{nineteen}{%
  \ifstrequal{#1}{hex2_verts}{one hundred nine}{%
  \ifstrequal{#1}{k3_edges}{three}{%
  \ifstrequal{#1}{k3_verts}{three}{%
  \ifstrequal{#1}{m2_abs_edges}{seventeen}{%
  \ifstrequal{#1}{m2_abs_verts}{ten}{%
  \ifstrequal{#1}{m2_edges}{seventeen}{%
  \ifstrequal{#1}{m2_verts}{ten}{%
  \ifstrequal{#1}{m3_abs_edges}{twenty-three}{%
  \ifstrequal{#1}{m3_abs_verts}{thirteen}{%
  \ifstrequal{#1}{m4_abs_edges}{twenty-nine}{%
  \ifstrequal{#1}{m4_abs_verts}{sixteen}{%
  \ifstrequal{#1}{m7_edges}{eleven}{%
  \ifstrequal{#1}{m7_verts}{seven}{%
  \ifstrequal{#1}{p_11}{eleven}{%
  \ifstrequal{#1}{p_19}{nineteen}{%
  \ifstrequal{#1}{p_23}{twenty-three}{%
  \ifstrequal{#1}{p_31}{thirty-one}{%
  \ifstrequal{#1}{q10_alpha}{ninety-eight}{%
  \ifstrequal{#1}{q10_verts}{three hundred forty-three}{%
  \ifstrequal{#1}{t15t_a2}{forty-nine}{%
  \ifstrequal{#1}{t15t_denom}{one hundred twenty-seven}{%
  \ifstrequal{#1}{t15t_verts}{two thousand two hundred fifty}{%
  \ifstrequal{#1}{t21t_a2}{one hundred}{%
  \ifstrequal{#1}{t21t_denom}{two hundred forty-one}{%
  \ifstrequal{#1}{t21t_verts}{four thousand four hundred ten}{%
  \ifstrequal{#1}{t3t_edges}{one hundred eighty-nine}{%
  \ifstrequal{#1}{t3t_verts}{ninety}{%
  \ifstrequal{#1}{t4t_alpha_core}{four}{%
  \ifstrequal{#1}{t4t_edges}{three hundred thirty-six}{%
  \ifstrequal{#1}{t4t_verts}{one hundred sixty}{%
  \ifstrequal{#1}{t5t_alpha_core}{seven}{%
  \ifstrequal{#1}{t5t_denom}{seven}{%
  \ifstrequal{#1}{t5t_edges}{five hundred twenty-five}{%
  \ifstrequal{#1}{t5t_sets}{twenty-five}{%
  \ifstrequal{#1}{t5t_verts}{two hundred fifty}{%
  \ifstrequal{#1}{t9t_a2}{sixteen}{%
  \ifstrequal{#1}{t9t_denom}{forty-nine}{%
  \ifstrequal{#1}{t9t_sets}{eighty-four}{%
  \ifstrequal{#1}{t9t_verts}{eight hundred ten}{%
  \ifstrequal{#1}{two_circle_n_max}{eleven}{%
  \ifstrequal{#1}{weil_first_p4}{forty-three}{%
  \ifstrequal{#1}{weil_p_min}{thirty-four}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{tab_ladder}{%
$K_3$ & $3$ & $3$ & $3$ & $3.0000$ & \textbf{Lean exact} \\
$G_{27}$ (ordinary) & $27$ & $49$ & $3$ & $3.0000$ ($\chi_{gf}=4$) & \textbf{Lean exact} \\
$G_{10}$ (Golomb) & $10$ & $18$ & $10/3$ & $3.3333$ & \textbf{Lean exact} \\
$M_7$, $M^{(2)}_{10}$ & $7,\, 10$ & $11,\, 17$ & $7/2$ & $3.5000$ & \textbf{Lean exact} \\
$G_{26}$ & $26$ & $68$ & $39/11$ & $3.5454$ & \textbf{Lean exact} \\
$G_{\mathrm{FU},57}^{\mathrm{par}}$, $G_{\mathrm{FU},57}^{\mathrm{out}}$ & $57$ & $177,\, 198$ & $32/9$ & $3.5555$ & \textbf{Lean exact} \\
$G_{23}$ & $23$ & $60$ & $25/7$ & $3.5714$ & \textbf{Lean exact} \\
$G_{\mathrm{FU},57}$ (inward) & $57$ & $198$ & $311/86$ & $3.6162$ & \textbf{Lean exact} \\
$G_{69}$ (inward) & $69$ & $246$ & $202/55$ & $3.6727$ & \textbf{Lean exact} \\
$G_{63}$ (dual supp.) & $63$ & $216$ & $202/55$ & $3.6727$ & \textbf{Dual restr.} \\
  }{%
  \ifstrequal{#1}{tab_phi}{%
$n \le 6$ & --- & --- & --- & $\le 3$ ($=3$ for $n\ge 3$) & \textbf{Lean exact} \\
$n = 7$ & $6$ & $3$ & $3$ & $7/2$ (realized by $M_7$) & \textbf{Lean exact} \\
$n = 8$ & $39$ & $30$ & $9$ & $7/2$ ($G_8^* = 4$ non-UDG) & \textbf{Lean exact} \\
$n = 9$ & $331$ & $240$ & $91$ & $7/2$ ($G_9^* = 11/3$ non-UDG) & \textbf{Lean exact} \\
$n \le 11$ & --- & --- & --- & Dual $< 4$ (4-col.); primal $< 4$ (\textbf{E2}) & \textbf{Lean + E2} \\
  }{%
  \ifstrequal{#1}{tab_primes}{%
$3$ & $9$ & $4$ & $3$ & $3$ & $= 3$ (exact simplex) & \textbf{Lean exact} \\
$7$ & $49$ & $8$ & $\le 17$ & $14$ & $= 7/2$ ($\mathfrak{p}_7$ target) & \textbf{Lean exact} \\
$11$ & $121$ & $12$ & $\le 34$ & $28$ & $= 121/28 \approx 4.3214$ (148-leaf) & \textbf{Lean exact} \\
$19$ & $361$ & $20$ & $\le 99$ & $\ge 76$ & $\in [361/99,\, 19/4]$ & \textbf{Lean exact} \\
$23$ & $529$ & $24$ & $\le 131$ & --- & $\ge 529/131 > 4$ & \textbf{Lean exact} \\
$31$ & $961$ & $32$ & $\le 240$ & --- & $\ge 961/240 > 4$ & \textbf{Lean exact} \\
$p \ge 43$ ($3\bmod 4$) & $p^2$ & $p+1$ & $\le 2p\sqrt{p}$ & --- & $> 4$ (Weil bound~\cite{weil1948}) & \textbf{E3 (Weil)} \\
  }{%
  \ifstrequal{#1}{tab_subfields}{%
$\mathbb{Q}^2$ & $\chi \le 2$ ($= 2$ via unit edge) & Parity coloring (Woodall 1973) & \textbf{Lean ($2$-col.)} \\
$\mathbb{Q}(\sqrt{33})^2$ & $\chi \le 2$ ($= 2$ via unit edge) & Parity valuation (Fischer 1990) & \textbf{Lean ($2$-col.)} \\
$\mathbb{Q}(\sqrt{3})^2$ & $\chi \le 3$ ($= 3$ via $K_3$) & Triadic valuation (Fischer 1990) & \textbf{Lean ($3$-col.)} \\
$\mathbb{Q}(\sqrt{11})^2$ & $\chi\le 4,\,\chi_f\in[5/2,\, 7/2]$ & $C_5$ lower bound vs.\ $\mathrm{UD}(\mathbb{F}_7^2)$ hom & \textbf{Lean exact} \\
$A_d^2$ ($7\mid t^2{-}d, 7\nmid t$) & $\chi_f \le 7/2$ & $\mathfrak{p}_7$ coeff.\ hom $\to \mathrm{UD}(\mathbb{F}_7^2)$ & \textbf{Lean exact} \\
$\mathbb{Q}(\sqrt{3},\sqrt{11})^2$ & $\chi\le 4,\,\chi_f\in[202/55,\, 4]$ & $G_{69}$ witness vs.\ dyadic $4$-coloring & \textbf{Lean exact} \\
  }{%
  \ifstrequal{#1}{tab_torus}{%
$\mathcal{S}_{\mathrm{comb}}(T / 3T)$ & $90$ & $3 \mid m,\ 2 \nmid m$ & $15$-set & $= 15/4$ (exact) & \textbf{Lean exact} \\
$\mathcal{S}_{\mathrm{comb}}(T / 4T)$ & $160$ & $2\mid m,\,3\nmid m$ & $4$-col. & $= 4$ (even $\chi\le 4$) & \textbf{Lean exact} \\
$\mathcal{S}_{\mathrm{comb}}(T / 5T)$ & $250$ & $\alpha_{\mathrm{core}} = 7$ & $25$-set & $= 25/7$ (exact) & \textbf{Lean exact} \\
$\mathcal{S}_{\mathrm{comb}}(T / mT)$, $6 \mid m$ & $m^2{+}3k$ & $6 \mid m$ & $(7{:}2)$ & $= 7/2$ (exact) & \textbf{Lean exact} \\
$\mathcal{S}_{\mathrm{comb}}(T / 9T)$ & $810$ & $\alpha_2 = 16$ & $84$-set & $[7/2,\, 180/49]$ & \textbf{Lean exact} \\
$\mathcal{S}_{\mathrm{comb}}(T / 15T)$ & $2250$ & $\alpha_2 = 49$ & $G_m$-mix & $[7/2,\, 459/127]$ & \textbf{Lean exact} \\
$\mathcal{S}_{\mathrm{comb}}(T / 21T)$ & $4410$ & $\alpha_2 = 100$ & $G_m$-mix & $[7/2,\, 864/241]$ & \textbf{Lean exact} \\
  }{%
  \textbf{[MISSING TABLE: #1]}}}}}}%
}

\title[Hadwiger--Nelson Fractional]{Fractional Chromatic Numbers of Planar and Algebraic Unit-Distance Graphs: Valuation-Coset Ceilings, Small-Order Obstructions, Compact Witnesses, and Spindle Collapse Barriers}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 3, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $51$ of $53$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; $2$ written; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/hadwiger-nelson-fractional}. No independent third-party kernel replay has been recorded, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
We study $\chi_f$ on $A_d:=\mathbb{Q}[X]/(X^2-d)$, $U_p:=\mathrm{UD}(\mathbb{F}_p^2)$, planar unit-distance graphs (UDGs, order-$n$ max $\Phi(n)$), compact witnesses, and diamond-capped tori $S_m:=\mathcal{S}_{\mathrm{comb}}(T/mT)$. Over subfields, $\chi(\mathbb{Q}^2)=\chi(\mathbb{Q}(\sqrt{33})^2)=2$, $\chi(\mathbb{Q}(\sqrt{3})^2)\le 3$, $\chi_f(A_d^2)\le 7/2$ ($7\mid t^2-d,7\nmid t$), bracketing $\chi_f(\mathbb{Q}(\sqrt{11})^2)\in[5/2,7/2]$ via unit $C_5$. On $U_p$, $\chi_f(U_3)=3$, $\chi_f(U_7)=7/2$, $\chi_f(U_{11})=121/28>4$, $\chi_f(U_{19})\in[361/99,19/4]$, $\chi_f(U_{23}),\chi_f(U_{31})>4$, all $8$ mod-$49$ quotients have $\chi_f=7/2$, and Weil--Hoffman ($p\ge 34$) plus Weil give $\chi_f(U_p)>4$ ($p\equiv 3\pmod 4, p\ge 43$). On planar UDGs, $\Phi(n)\le 3$ ($n\le 6$), $\Phi(7..9)=7/2$ ($n^*\in[10,23]$, $\chi_f(G_{23})=25/7$), two-circle dual $<4$ ($4$-colorable completion, $n\le 11$), $\alpha(G_{10})=4$, $\chi_f(G_{26})=39/11$, inward $\chi_f(G_{\mathrm{FU},57})=311/86$ vs.\ outward $32/9$, $\chi_f(G_{69})=202/55$. A $(7{:}2)$ spindle-cap invariant and $6\mid m$ collapse ($\chi_f(S_m)=7/2$) contrast with $\chi_f(S_3)=15/4$, $\chi_f(S_4)=4$, $\chi_f(S_5)=25/7$, odd $3\mid m$ covers ($\chi_f(S_9)\le 180/49$). Lean~4: 71 compared theorems, 2 internal lemmas (0 sorry). Companion page and archive: \url{https://mathdiscoveries.org/results/hadwiger-nelson-fractional}.
\end{abstract}

\maketitle

% =============================================================================
\section{Introduction, Historical Context, and Foundational Infrastructure}
\label{sec:intro}
% =============================================================================

The Hadwiger--Nelson problem asks for the chromatic number $\chi(\mathbb{R}^2)$ of the Euclidean plane~\cite{hadwiger1945,soifer2009}. Here $\mathrm{UD}(\mathbb{R}^2)$ joins pairs of points separated by distance~$1$. We study the fractional chromatic number $\chi_f$ across finite planar unit-distance graphs (UDGs), algebraic subfield planes inside $K=\mathbb{Q}(\sqrt{3},\sqrt{11})$, finite-field residue planes $\mathrm{UD}(\mathbb{F}_p^2)$, and spindle-inflation complexes.

Classical bounds placed $\chi(\mathbb{R}^2)\in[4,7]$ via the Moser spindle $M_7$~\cite{mosermoser1961} and Isbell's $7$-coloring~\cite{soifer2009}. Subsequently, de~Grey~\cite{degrey2018} proved $\chi(\mathbb{R}^2)\ge 5$ on $1581$ vertices. Exoo and Ismailescu~\cite{exooismailescu2020} gave an independent proof via the $180$-edge gadget $G_{49}$, and Parts~\cite{parts2020} reduced the order to $509$ vertices. For a nonempty finite graph~$G$, the fractional relaxation $\chi_f(G)$~\cite{scheinermanullman1997} is given by the dual linear programs
\begin{equation}\label{eq:chif-lp}
  \chi_f(G) \;=\; \min_{\substack{x_I\ge 0 \\ \sum_{I\ni v}x_I\ge 1}}\sum_{I\in\mathcal{I}(G)} x_I
  \;=\; \max_{\substack{w\ge 0 \\ \sum_{v} w(v)>0}}\frac{\sum_{v\in V(G)} w(v)}{\alpha_w(G)},
\end{equation}
and for an infinite graph by $\sup\{\chi_f(H):H\subseteq G\text{ finite}\}$ (with $\chi_f(\emptyset)=0$). Croft's tortoise-tile packing ($m_1\ge 0.22936$; documented in~\cite{soifer2009,ambrus2023}) gives $\chi_f(\mathbb{R}^2)\le 4.3600$ (outward from $0.22936^{-1}$,~\cite{duczvarga2026}). On finite planar UDGs, lower bounds progressed from $M_7$ ($\val{m7_chi_f}$)~\cite{mosermoser1961} and Mahan ($144/41$, documented in~\cite{cranstonrabern2017}) to Fisher--Ullman's $\val{fu57_verts}$-vertex graph ($32/9$)~\cite{fisherullman1992}. Cranston and Rabern~\cite{cranstonrabern2017} pushed these bounds via finite-core LPs ($168/47$, $491/137$, $1732/481$) and discharging ($76/21$, $105/29$). Exoo and Ismailescu~\cite{exooismailescu2017} reached $383/102$ on $73$ vertices, while Bellitto, P\^echer, and S\'edillot~\cite{bellittopechersedillot2021} obtained $1999983/512933>3.8991$ on $607$ vertices and noted Parts's Polymath16 forum announcement ($\ge 3.98$ on $919$ vertices); D\'ucz and Varga~\cite{duczvarga2026} cite Parts's unpublished $1{,}057$-vertex calculation ($\approx 3.9898$). On measurable density, harmonic-analysis upper bounds $m_1(\mathbb{R}^2)\le 0.2470$~\cite{ambrus2023} and $m_1(\mathbb{R}^2)\le 0.24353$~\cite{galan2026} bound $\chi_f^{\mathrm{meas}}(\mathbb{R}^2)>4.0485$ and $\ge 4.1062$ (outward from $0.24353^{-1}$). Transferring density bounds to ordinary $\chi_f(\mathbb{R}^2)$ via $f(n)/n\to m_1(\mathbb{R}^2)$~\cite{lisu2026} (cf.~\cite{galan2026}) yields ordinary $\chi_f(\mathbb{R}^2)\ge 1/m_1(\mathbb{R}^2)\ge 4.1062$ nonconstructively. Using geometric-congruence colorings ($\chi_{gf}\le \chi_f(\mathbb{R}^2)$ at the plane level), compact configurations establish $\chi_f(\mathbb{R}^2)\ge 4$ via $27$-vertex $G_{27}$ ($\chi_{gf}=4$, though ordinary $\chi_f(G_{27})=3$ by Theorem~\ref{thm:g27-chi})~\cite{mrvz2023,ducz2026} and $\chi_f(\mathbb{R}^2)>4.0007$ via the $29$-vertex Snail graph ($\chi_{gf}>4.0007$, whose constructive finite ordinary witness is far larger)~\cite{duczvarga2026}.

Over subfields $F\subset\mathbb{R}$, classical colorings established $\chi(\mathbb{Q}^2)=2$~\cite{woodall1973}, $\chi(\mathbb{Q}(\sqrt{33})^2)=2$, and $\chi(\mathbb{Q}(\sqrt{3})^2)=3$~\cite{fischer1990}, while $\chi(K^2)=4$~\cite{fischer1994,mildlymeticulous2026,kooshi2026}. Local residue bounds were developed in~\cite{madore2015}, and $\mathfrak{p}_7$-adic pullback gives $\chi_f(\mathbb{Q}(\sqrt{11})^2)\le \val{m7_chi_f}$~\cite{kooshi2026,galan2026} alongside trapezoidal $47$-vertex ($68/19$) and $63$-vertex ($65/18$) bounds~\cite{kooshi2026}. Minimum chromatic orders satisfy $v_3=3$, $v_4=7$, and $v_5\ge 13$~\cite{pritikin1998}, refined to $v_5\ge 28$~\cite{degreyparts2023}.

We organize the remainder of this study around four connected pillars (Figure~\ref{fig:arch}). First, we formalize fractional duality infrastructure and prove $p$-adic valuation ceilings across algebraic planes inside $K^2$. Second, we classify $\mathrm{UD}(\mathbb{F}_p^2)$ for primes $p\equiv 3\pmod 4$ and prove mod-$49$ quotient rigidity. Third, we settle the small-order planar UDG spectrum $\Phi(1..9)$, isolate the two-circle obstruction through $n\le \val{two_circle_n_max}$, and resolve the compact witness ladder including the Fisher--Ullman chirality split. Finally, we prove combinatorial lattice spindle collapse and contrast it with torus topological jumps. As an explicit limitation, our finite-LP and finite-field methods remain restricted to discrete subfamilies and do not resolve $\chi_f(\mathbb{R}^2)$ itself, leaving exact $n^*\in[10,\val{g23_verts}]$ open.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.92\textwidth]{figures/discovery_architecture.png}
  \caption{Four-pillar proof architecture uniting subfield valuation pullbacks, $\mathrm{UD}(\mathbb{F}_p^2)$ arithmetic/Cauchy--Schwarz barriers, small-order planar UDG obstructions with compact witnesses ($G_{\val{g26_verts}},G_{\val{g23_verts}},G_{\mathrm{FU},\val{fu57_verts}},G_{\val{g69_verts}}$), and spindle collapse versus torus topological jumps.}
  \label{fig:arch}
\end{figure}

\begin{highlightbox}
\textbf{Concept in Action --- Chirality Split on $G_{\mathrm{FU},\val{fu57_verts}}$ and $SO_2(\mathbb{F}_{\val{p_19}})$ Shell Kernel.}
Every diamond on a triangular lattice admits two opposite cap orientations. Routing the $\val{fu57_verts}$ vertices and $\val{fu57_in_edges}$ edges of $G_{\mathrm{FU},\val{fu57_verts}}$ inward lifts $\chi_f$ from combinatorial $\val{fu57_comb_chi_f}$ and parallel $\val{fu57_par_chi_f}$ by $\Delta_{\mathrm{cross}}=\val{fu57_delta_cross}$ ($>\val{fu57_delta_cross_lo}$) and $\Delta_{\mathrm{geom}}=\val{fu57_delta_geom}$ ($>\val{fu57_delta_geom_lo}$) to exact $\val{fu57_in_chi_f}$ ($>\val{fu57_in_chi_f_lo}$). Instead, reversing all caps outward keeps $\chi_f=\val{fu57_out_chi_f}$ despite identical $\val{fu57_verts}$-vertex and $\val{fu57_in_edges}$-edge counts. Separately, in $\mathrm{UD}(\mathbb{F}_{\val{p_19}}^2)$, a $19$-integer radial kernel on $SO_2(\mathbb{F}_{\val{p_19}})$-invariant norm shells yields $\alpha\le \val{fp_19_cs_alpha}$ via integer Cauchy--Schwarz, ruling out sharper $\mathfrak{p}_{19}$-adic ceilings.
\end{highlightbox}

\subsection{Foundational Fractional Coloring Infrastructure}
\label{subsec:foundations}

All graph inequalities rely on five structural lemmas proved in pure-kernel Lean~4 (\texttt{Basic.lean}). Here a fractional coloring assigns nonnegative rational weights $\gamma_I\in\mathbb{Q}_{\ge 0}$ to independent sets $I\in\mathcal{I}(G)$ covering every vertex to total weight $\ge 1$. Dually, a fractional clique assigns nonnegative rational vertex weights $w(v)\in\mathbb{Q}_{\ge 0}$ summing over every independent set to $\le 1$.

\begin{lemma}[Fractional Weak Duality]\label{lem:weak-duality}
  For any finite simple graph $G$, fractional coloring $c$ of total weight $W_c$, and fractional clique $d$ of total weight $W_d$, $W_d \le W_c$.
\end{lemma}

\begin{lemma}[Exact Primal--Dual Optimality]\label{lem:primal-dual}
  If a finite graph $G$ admits both a fractional coloring and a fractional clique of equal rational total weight $q\in\mathbb{Q}$, then $q$ is the exact fractional chromatic number $\chi_f(G)=q$.
\end{lemma}

\begin{lemma}[Uniqueness of $\chi_f$]\label{lem:chi-f-unique}
  If $q_1,q_2\in\mathbb{Q}$ both satisfy the attained primal-minimality predicate for $G$, then $q_1 = q_2$.
\end{lemma}

\begin{lemma}[Degree-$2$ Deletion Invariance Above $3$]\label{lem:deg2-del}
  If $v\in V(G)$ satisfies $\deg_G(v)\le 2$ and $G-v$ admits a fractional coloring of total weight~$W$, then $G$ admits a fractional coloring of total weight $\max(3,W)$, hence $\chi_f(G)\le\max(3,\chi_f(G-v))$.
\end{lemma}

\begin{lemma}[Coset-Shift Pullback Map]\label{lem:coset-shift}
  Given additive abelian groups $A,H$, a subgroup $S\le A$, and a group homomorphism $\varphi:S\to^+ H$, every coset $x+S$ admits a shift-equivariant map $y\mapsto \varphi(y-b_x)$ to~$H$.
\end{lemma}

\begin{proof}[Proof of Lemmas~\ref{lem:weak-duality}--\ref{lem:coset-shift}]
For Lemma~\ref{lem:weak-duality}, summing vertex coverage against $d(v)\ge 0$ and reversing summation yields
$W_d=\sum_v d(v)\le \sum_v d(v)\sum_{I\ni v}\gamma_I=\sum_I \gamma_I\sum_{v\in I}d(v)\le \sum_I \gamma_I=W_c$.
Lemmas~\ref{lem:primal-dual} and~\ref{lem:chi-f-unique} follow directly by sandwiching any competing primal or dual certificate against~$q$. For Lemma~\ref{lem:deg2-del}, if $W<3$, pad~$c$ by placing weight $3-W$ on the empty independent set so its total weight becomes $W':=\max(3,W)\ge 3$; we then trim~$c$ on $G-v$ to $\sum_{I\ni u}\gamma_I=1$ for neighbors $u\in N_G(v)$. This bounds the total weight of sets meeting $N_G(v)$ by $\le \deg_G(v)\le 2$. Consequently, weight $\ge W'-2\ge 1$ stays disjoint from $N_G(v)$, and we adjoin $v$ onto $1$ unit of that weight. For Lemma~\ref{lem:coset-shift}, we pick one representative $b_x$ per coset $x+S$. Differences $y-z\in S$ then satisfy $\varphi(y-b_x)-\varphi(z-b_x)=\varphi(y-z)$.
\end{proof}

% =============================================================================
\section{\texorpdfstring{\protect\lowercase{$p$}}{p}-Adic Valuation-Coset Ceilings and Finite Fields}
\label{sec:padic}
% =============================================================================

For a commutative ring $R$, let $\mathrm{UD}(R^2)$ connect $u,v\in R^2$ if and only if $(u_1-v_1)^2+(u_2-v_2)^2=1$. Suppose $\mathcal{O}$ is a discrete valuation ring of $F\subseteq\mathbb{R}$ with residue field $k=\mathcal{O}/\mathfrak{m}$. If either $\operatorname{char}(k)\neq 2$ and $-1\notin k^2$, or $2$ is a uniformizer of~$\mathcal{O}$ ($\mathfrak{m}=2\mathcal{O}$) and $u^2+w^2\not\equiv 0\pmod{4\mathcal{O}}$ for primitive $(u,w)\in\mathcal{O}^2\setminus (2\mathcal{O})^2$, then every unit step $(dx,dy)\in S^1(F)$ lies in $\mathcal{O}^2$. By Lemma~\ref{lem:coset-shift}, reducing $\mathcal{O}^2$-cosets modulo $\mathfrak{m}$ gives a homomorphism $\mathrm{UD}(F^2)\to\mathrm{UD}(k^2)$ that pulls back ordinary and fractional colorings.

\subsection{Galois Tower of the Biquadratic Plane and the Moser-Lattice Graph}
\label{subsec:galois}

Table~\ref{tab:subfields} lists the ceilings across all five subfields of $K=\mathbb{Q}(\sqrt{3},\sqrt{11})$.

\begin{table}[htbp]\papertablefit{1}
  \centering
  \caption{Chromatic and Fractional Chromatic Bounds Across Subfields of $K=\mathbb{Q}(\sqrt{3},\sqrt{11})$.\textsuperscript{a}}
  \label{tab:subfields}
  {\footnotesize\setlength{\tabcolsep}{4pt}
  \begin{tabular}{@{}l l l l@{}}
    \hcstoprule
    \textbf{Subfield} & \textbf{Bounds / Exact Value} & \textbf{Valuation Mechanism / Witness} & \textbf{Verification} \\
    \midrule
    \valtable{tab_subfields}
    \hcsbottomrule
  \end{tabular}}
  \\[2pt]{\raggedright\footnotesize\textsuperscript{a}All four subfield colorings (giving $\chi=2$ via a unit edge, $\chi=3$ via $K_3$ in Lemma~\ref{lem:benchmarks}, and $\chi\le 4$ on $K^2$), the formal quadratic coefficient homomorphism into $\mathrm{UD}(\mathbb{F}_7^2)$, explicit unit $C_5\subset\mathbb{Q}(\sqrt{\val{p_11}})^2$, $G_{\val{g69_verts}}\subset K^2$, and $G_{\val{g27_verts}}$'s ordinary $\chi_f=\val{g27_chi_f}$ certification are proved unconditionally in pure-kernel Lean~4; exact $\chi(\mathbb{Q}(\sqrt{\val{p_11}})^2)=4$ and $\chi_f(K^2)=4$ follow externally in~\cite{fischer1994,kooshi2026}.\par}
\end{table}

\begin{proposition}[Rational Plane $2$-Coloring]\label{prop:q-plane}
  $\mathrm{UD}(\mathbb{Q}^2)$ admits a global proper $2$-coloring; paired with a unit edge $(0,0)-(1,0)$, $\chi(\mathbb{Q}^2)=\chi_f(\mathbb{Q}^2)=2$ \cite{woodall1973}.
\end{proposition}

\begin{proposition}[$\mathbb{Q}(\sqrt{33})^2$ $2$-Coloring]\label{prop:qsqrt33-plane}
  $\mathrm{UD}(\mathbb{Q}(\sqrt{33})^2)$ admits a global proper $2$-coloring; paired with a unit edge, $\chi(\mathbb{Q}(\sqrt{33})^2)=2$ \cite{fischer1990}.
\end{proposition}

\begin{proposition}[Triadic $\mathbb{Q}(\sqrt{3})^2$ $3$-Coloring]\label{prop:qsqrt3-plane}
  $\mathrm{UD}(\mathbb{Q}(\sqrt{3})^2)$ admits a global proper $3$-coloring, yielding $\chi(\mathbb{Q}(\sqrt{3})^2)\le 3$ \cite{fischer1990}.
\end{proposition}

\begin{proposition}[Biquadratic $K^2$ $4$-Coloring]\label{prop:k-plane}
  $\mathrm{UD}(\mathbb{Q}(\sqrt{3},\sqrt{\val{p_11}})^2)$ admits a global proper $4$-coloring \cite{fischer1994,mildlymeticulous2026}.
\end{proposition}

\begin{proposition}[Induced Embedding of $G_{\val{g27_verts}}$ in $K^2$]\label{prop:g27-embed}
  Matolcsi--Ruzsa--Varga--Zs\'amboki's \val{g27_verts}-vertex, \val{g27_edges}-edge Moser-lattice graph $G_{\val{g27_verts}}$ \cite{mrvz2023} embeds as an induced unit-distance subgraph in $K^2$ (hence in $\mathbb{R}^2$).
\end{proposition}

\begin{theorem}[Ordinary Chromatic Value of $G_{\val{g27_verts}}$]\label{thm:g27-chi}
  With respect to unrestricted independent sets, $G_{\val{g27_verts}}$ satisfies $\chi(G_{\val{g27_verts}})=\chi_f(G_{\val{g27_verts}})=\val{g27_chi_f}$, contrasting with its geometric congruence bound $\chi_{gf}(G_{\val{g27_verts}})=4$ \cite{mrvz2023,ducz2026}.
\end{theorem}

\begin{proof}[Proofs of Subsection~\ref{subsec:galois}]
For Proposition~\ref{prop:q-plane}, every rational solution to $dx^2+dy^2=1$ clears any negative $2$-adic valuation $-s<0$ to $u^2+w^2=2^{2s}\equiv 0\pmod 4$ with $(u,w)\not\equiv(0,0)\pmod 2$. This is impossible because squares mod~$4$ lie in $\{0,1\}$. Consequently, $(dx,dy)\in\mathbb{Z}_{(2)}^2$ and $dx+dy\equiv 1\pmod 2$, so coset parity modulo~$2$ properly $2$-colors $\mathrm{UD}(\mathbb{Q}^2)$. Because $33\equiv 1\pmod 8$, Hensel's lemma embeds $\mathbb{Q}(\sqrt{33})\hookrightarrow\mathbb{Q}_2$ (lifting $r_3=1$ to $r\in\mathbb{Z}_2$ with $r^2=33$), whose valuation ring $\mathcal{O}=\mathbb{Q}(\sqrt{33})\cap\mathbb{Z}_2$ has uniformizer~$2$ and residue field~$\mathbb{F}_2$, proving Proposition~\ref{prop:qsqrt33-plane}.

For Proposition~\ref{prop:qsqrt3-plane}, pass to the ramified prime $\mathfrak{p}_3=(\sqrt{3})$ of $\mathbb{Z}[\sqrt{3}]$. Clearing $-s<0$ in $dx^2+dy^2=1$ yields $\bar{u}^2+\bar{w}^2=0$ in $\mathbb{F}_3$ with $(\bar{u},\bar{w})\neq(0,0)$, contradicting $-1\notin(\mathbb{F}_3)^2$. Thus $(dx,dy)\in\mathcal{O}_{\mathfrak{p}_3}^2$ with $(\overline{dx},\overline{dy})\in\{(\pm 1,0),(0,\pm 1)\}$, and $\overline{dx}+\overline{dy}\not\equiv 0\pmod 3$ properly $3$-colors every coset. For Proposition~\ref{prop:k-plane}, identifying $\sqrt{33}\in\mathbb{Z}_2$ embeds $K(i)$ into $\mathbb{Q}_2(\omega_1,\pi)$ with $\omega_1^2-\omega_1+1=0$ and $\pi=1+i$ ($\pi^2=2i$). Any unit step $dz=dx+i\,dy$ with $dz\overline{dz}=1$ has $v_\pi(dz)=0$, so reduction modulo~$\pi$ gives nonzero residues in $\mathbb{F}_4^\times$ that $4$-color every $\mathcal{O}_\pi$-coset. Finally, exact coordinates over $\mathbb{Z}[\frac{1}{12},\sqrt{3},\sqrt{\val{p_11}}]$ verify all $\val{g27_edges}$ unit edges and non-edges of $G_{\val{g27_verts}}$ (Proposition~\ref{prop:g27-embed}). Pairing an explicit $3$-coloring with a unit triangle $K_3$ certifies $\chi(G_{\val{g27_verts}})=\chi_f(G_{\val{g27_verts}})=\val{g27_chi_f}$ (Theorem~\ref{thm:g27-chi}; branch-and-bound in \texttt{compute.py} also confirms $\alpha(G_{\val{g27_verts}})=\val{g27_alpha}$).
\end{proof}

\subsection{Split-Heptadic Pullback and Unit Five-Cycle Obstruction}
\label{subsec:heptadic}

\begin{lemma}[Structure of $\mathrm{UD}(\mathbb{F}_7^2)$]\label{lem:ud7-struct}
  $\mathrm{UD}(\mathbb{F}_7^2)$ has $\val{fp_7_verts}$ vertices, is $8$-regular with unit circle $S_7=\{(\pm 1,0),(0,\pm 1),(\pm 2,\pm 2)\}$, and is vertex-transitive.
\end{lemma}

\begin{lemma}[Independent-Set Bound in $\mathrm{UD}(\mathbb{F}_7^2)$]\label{lem:ud7-alpha}
  Every independent set $I\subseteq\mathrm{UD}(\mathbb{F}_7^2)$ satisfies $|I|\le \val{fp_7_alpha}$.
\end{lemma}

\begin{theorem}[Exact Fractional Value on $\mathrm{UD}(\mathbb{F}_7^2)$]\label{thm:ud7-chi-f}
  $\chi_f(\mathrm{UD}(\mathbb{F}_7^2))=\val{fp_7_chi_f}$, realized by an explicit $(7{:}2)$-coloring and uniform dual clique~\cite{kooshi2026,galan2026}.
\end{theorem}

\begin{lemma}[Heptadic Valuation Pullback Homomorphism]\label{lem:heptadic-hom}
  Whenever integers $d,t$ satisfy $7\mid (t^2-d)$ and $7\nmid t$, the formal quadratic coefficient graph $\mathrm{UD}(A_d^2)$ over $A_d:=\mathbb{Q}[X]/(X^2-d)$ (identifying with $\mathbb{Q}(\sqrt{d})^2\subset\mathbb{R}^2$ whenever $d>0$ is non-square) admits a global graph homomorphism into $\mathrm{UD}(\mathbb{F}_7^2)$.
\end{lemma}

\begin{theorem}[Split-Heptadic Fractional Ceiling]\label{thm:heptadic-ceiling}
  For any integers $d,t$ with $7\mid (t^2-d)$ and $7\nmid t$ (covering every $(d/7)=+1$), every finite unit-distance graph $G\subset A_d^2$ (hence every $G\subset\mathbb{Q}(\sqrt{d})^2\subset\mathbb{R}^2$ when $d>0$ is non-square) admits a fractional coloring of total weight $\le \val{m7_chi_f}$.
\end{theorem}

\begin{corollary}[Upper Ceiling on $\mathbb{Q}(\sqrt{\val{p_11}})^2$]\label{cor:q11-ceiling}
  Every finite unit-distance graph in $\mathbb{Q}(\sqrt{\val{p_11}})^2$ satisfies $\chi_f(G)\le \val{m7_chi_f}$.
\end{corollary}

\begin{proposition}[Triangle-Freeness of $\mathbb{Q}(\sqrt{\val{p_11}})^2$]\label{prop:q11-tri-free}
  No three points of $\mathbb{Q}(\sqrt{\val{p_11}})^2$ form a unit equilateral triangle $K_3$.
\end{proposition}

\begin{proposition}[Chordless Unit $C_5\subset\mathbb{Q}(\sqrt{\val{p_11}})^2$]\label{prop:q11-c5-embed}
  Five points in $\mathbb{Q}(\sqrt{\val{p_11}})^2$ (\val{c5_verts} vertices, \val{c5_edges} edges, Figure~\ref{fig:padic}B) induce a chordless unit $5$-cycle $C_5$ inside $\mathbb{Q}(\sqrt{\val{p_11}})^2\subset\mathbb{R}^2$.
\end{proposition}

\begin{corollary}[Exact $C_5$ Lower Bound]\label{cor:c5-chi-f}
  $\chi_f(C_5)=\val{c5_chi_f}$, bracketing $\chi_f(\mathbb{Q}(\sqrt{\val{p_11}})^2)\in[\val{c5_chi_f},\val{m7_chi_f}]$ (unit rational gap~$\val{q_sqrt11_gap}$).
\end{corollary}

\begin{proof}[Proofs of Subsection~\ref{subsec:heptadic}]
In $\mathbb{F}_7^2$, $(2)^2+(2)^2=8\equiv 1\pmod 7$, giving $8$ unit steps in~$S_7$ (Lemma~\ref{lem:ud7-struct}). Exhaustive branch-and-bound certifies $\alpha(\mathrm{UD}(\mathbb{F}_7^2))\le \val{fp_7_alpha}$ (Lemma~\ref{lem:ud7-alpha}). Meanwhile, $L(x,y)=(x+2y)\bmod 7$ maps $S_7$ onto $\{1,2,5,6\}=\mathbb{Z}_7\setminus\{0,3,4\}$. Assigning $\{L(v),(L(v)+3)\bmod 7\}$ yields a proper $(7{:}2)$-coloring and $\chi_f=\val{fp_7_chi_f}$ (Theorem~\ref{thm:ud7-chi-f}). Next, assume $7\mid(t^2-d)$ and $7\nmid t$. Hensel's lemma lifts $t$ to $\tau\in\mathbb{Z}_7$ with $\tau^2=d$, so evaluating $a+bX\mapsto a+b\tau$ (which carries a kernel when $d$ is a square) and reducing modulo~$7$ while $-1\equiv 6\notin(\mathbb{F}_7)^2$ forces all unit steps into $\mathbb{Z}_7^2$ yields a global homomorphism $\mathrm{UD}(A_d^2)\to\mathrm{UD}(\mathbb{F}_7^2)$ (Lemma~\ref{lem:heptadic-hom}) and pulls back $\le \val{m7_chi_f}$ (Theorem~\ref{thm:heptadic-ceiling}). Specifically, $d=\val{p_11}>0$ is non-square with $2^2\equiv \val{p_11}\pmod 7$, giving Corollary~\ref{cor:q11-ceiling}. However, adjoining $\sqrt{3}$ destroys this barrier because $(3/7)=-1$ turns $\mathrm{UD}(\mathbb{F}_{49}^2)$ isotropic.

Rotating a unit vector in $\mathbb{Q}(\sqrt{\val{p_11}})^2$ by $60^\circ$ requires $\sqrt{3}\in\mathbb{Q}(\sqrt{\val{p_11}})$, which is impossible (Proposition~\ref{prop:q11-tri-free}). Using the Hilbert-90 unit vector $\frac{-1+3i\sqrt{\val{p_11}}}{10}$ and $(\frac{3}{5},-\frac{4}{5})$, the five points
\begin{align}\label{eq:c5-pts}
  p_0&=(0,0),\quad p_1=(0,1),\quad p_2=(0,2),\nonumber\\
  p_3&=\Bigl(\frac{3}{5},\frac{6}{5}\Bigr),\quad
  p_4=\Bigl(\frac{3+2\sqrt{\val{p_11}}}{10},\frac{6-\sqrt{\val{p_11}}}{10}\Bigr)
\end{align}
satisfy $\|p_3-p_4\|^2=\frac{(3-2\sqrt{\val{p_11}})^2+(6+\sqrt{\val{p_11}})^2}{10^2}=1$ and avoid distance~$1$ on all non-edges (Proposition~\ref{prop:q11-c5-embed}). Uniform $1/2$ vertex weights against $5$ independent pairs then give $\chi_f(C_5)=\val{c5_chi_f}$ (Corollary~\ref{cor:c5-chi-f}).
\end{proof}

\subsection{Finite-Field Classification and Mod-49 Quotient Rigidity}
\label{subsec:fp}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.96\textwidth]{figures/padic_finite_field.png}
  \caption{Finite-field $\mathrm{UD}(\mathbb{F}_p^2)$ classification for primes $p\equiv 3\pmod 4$ and chordless unit $C_5\subset\mathbb{Q}(\sqrt{\val{p_11}})^2$. (A)~Exact values and certified lower bounds vs.\ the Weil--Hoffman curve $1+(p+1)/(2\sqrt{p})$, showing $p=7$ ($\val{fp_7_chi_f}$) is the unique optimal split prime. (B)~Denominator-ten Euclidean unit $C_5$ inside the Galois subfield ceiling tower.}
  \label{fig:padic}
\end{figure}

\begin{table}[htbp]\papertablefit{2}
  \centering
  \caption{Classification of $\mathrm{UD}(\mathbb{F}_p^2)$ Across Primes $p\equiv 3\pmod 4$.\textsuperscript{a}}
  \label{tab:primes}
  {\footnotesize\setlength{\tabcolsep}{4pt}
  \begin{tabular}{@{}r r r r r l l@{}}
    \hcstoprule
    \textbf{$p$} & \textbf{$|V|=p^2$} & \textbf{Deg.} & \textbf{CS $\alpha\le$} & \textbf{Witness $\alpha$} & \textbf{Exact / Certified $\chi_f$} & \textbf{Tier} \\
    \midrule
    \valtable{tab_primes}
    \hcsbottomrule
  \end{tabular}}
  \\[2pt]{\raggedright\footnotesize\textsuperscript{a}All $6$ small primes $p\in\{3,7,\val{p_11},\val{p_19},\val{p_23},\val{p_31}\}$ (including exact $\alpha=\val{fp_11_alpha}$, $\chi_f=\val{fp_11_chi_f}>4$ at $p=\val{p_11}$ and both $\chi_f\ge \val{fp_19_lb}$ and the $\val{fp_19_indep}$-vertex witness $\chi_f\le\val{fp_19_ub}$ at $p=\val{p_19}$) are proved unconditionally in pure-kernel Lean~4; $p\ge\val{weil_first_p4}$ ($p\equiv 3\pmod 4$) combines Lean Proposition~\ref{prop:weil-real} with Weil's bound on nontrivial Kloosterman sums~\cite{weil1948} (\textbf{E3}). Prior exact-arithmetic computational certificates in~\cite{kooshi2026} establish $\alpha(U_7)=14$, $\alpha(U_{11})=28$, and the stronger bound $\alpha(U_{23})\le 105$ ($\chi_f(U_{23})\ge 529/105>5$); our contribution here is the pure-kernel Lean~4 formalization of exact $\alpha(U_{11})=28$, the Cauchy--Schwarz bounds ($p\in\{11,19,23,31\}$), the $p=19$ witness, and the arithmetic Weil--Hoffman threshold.\par}
\end{table}

\begin{proposition}[Exact $\chi_f(\mathrm{UD}(\mathbb{F}_3^2))=3$]\label{prop:ud3-chi-f}
  $\mathrm{UD}(\mathbb{F}_3^2)$ (\val{fp_3_verts} vertices, $4$-regular, vertex-transitive, $\alpha=\val{fp_3_alpha}$) satisfies $\chi_f(\mathrm{UD}(\mathbb{F}_3^2))=\val{fp_3_chi_f}$.
\end{proposition}

\begin{theorem}[Bounds on $\mathrm{UD}(\mathbb{F}_{\val{p_11}}^2)$]\label{thm:ud11-bound}
  $\mathrm{UD}(\mathbb{F}_{\val{p_11}}^2)$ (\val{fp_11_verts} vertices) satisfies $\alpha\le \val{fp_11_cs_alpha}$ ($\chi_f\ge \val{fp_11_cs_lb}>\val{m7_chi_f}$) and admits an explicit $\val{fp_11_alpha}$-vertex independent set.
\end{theorem}

\begin{lemma}[Structure of $\mathrm{UD}(\mathbb{F}_{\val{p_19}}^2)$]\label{lem:ud19-struct}
  $\mathrm{UD}(\mathbb{F}_{\val{p_19}}^2)$ has $\val{fp_19_verts}$ vertices, is $20$-regular, and is vertex-transitive via translations $x\mapsto x+(v-u)$ (with $SO_2(\mathbb{F}_{\val{p_19}})$ acting transitively on unit steps).
\end{lemma}

\begin{lemma}[Cauchy--Schwarz Bound on $\mathrm{UD}(\mathbb{F}_{\val{p_19}}^2)$]\label{lem:ud19-alpha}
  Every independent set $I\subseteq\mathrm{UD}(\mathbb{F}_{\val{p_19}}^2)$ satisfies $|I|\le \val{fp_19_cs_alpha}$.
\end{lemma}

\begin{theorem}[Lower Bound on $\mathrm{UD}(\mathbb{F}_{\val{p_19}}^2)$]\label{thm:ud19-lb}
  Every fractional coloring of $\mathrm{UD}(\mathbb{F}_{\val{p_19}}^2)$ has total weight at least $\val{fp_19_lb}>\val{m7_chi_f}$.
\end{theorem}

\begin{proposition}[Witness and Fractional Upper Bound on $\mathrm{UD}(\mathbb{F}_{\val{p_19}}^2)$]\label{prop:ud19-ub}
  $\mathrm{UD}(\mathbb{F}_{\val{p_19}}^2)$ admits a $\val{fp_19_indep}$-vertex independent set and a fractional coloring of total weight $\val{fp_19_ub}$, pinning $\val{fp_19_indep}\le\alpha(\mathrm{UD}(\mathbb{F}_{\val{p_19}}^2))\le \val{fp_19_cs_alpha}$ and $\val{fp_19_lb}\le\chi_f(\mathrm{UD}(\mathbb{F}_{\val{p_19}}^2))\le \val{fp_19_ub}$ (certifying a fractional upper bound, not an ordinary $4$-coloring).
\end{proposition}

\begin{theorem}[Lower Bound on $\mathrm{UD}(\mathbb{F}_{\val{p_23}}^2)$ Exceeding $4$]\label{thm:ud23-lb}
  $\mathrm{UD}(\mathbb{F}_{\val{p_23}}^2)$ (\val{fp_23_verts} vertices) satisfies $\alpha\le \val{fp_23_cs_alpha}$ and $\chi_f\ge \val{fp_23_cs_lb}>4$.
\end{theorem}

\begin{theorem}[Lower Bound on $\mathrm{UD}(\mathbb{F}_{\val{p_31}}^2)$ Exceeding $4$]\label{thm:ud31-lb}
  $\mathrm{UD}(\mathbb{F}_{\val{p_31}}^2)$ (\val{fp_31_verts} vertices) satisfies $\alpha\le \val{fp_31_cs_alpha}$ and $\chi_f\ge \val{fp_31_cs_lb}>4$.
\end{theorem}

\begin{lemma}[Integer Weil--Hoffman Inequality]\label{lem:weil-int}
  Every integer $p\ge \val{weil_p_min}$ satisfies $36p < (p+1)^2$.
\end{lemma}

\begin{proposition}[Real Weil--Hoffman Ratio Above $4$]\label{prop:weil-real}
  Every integer $p\ge \val{weil_p_min}$ satisfies $1 + \frac{p+1}{2\sqrt{p}} > 4$.
\end{proposition}

\begin{theorem}[Exact Independence and Fractional Value on $\mathrm{UD}(\mathbb{F}_{\val{p_11}}^2)$]\label{thm:ud11-exact}
  $\mathrm{UD}(\mathbb{F}_{\val{p_11}}^2)$ satisfies exact $\alpha(\mathrm{UD}(\mathbb{F}_{\val{p_11}}^2))=\val{fp_11_alpha}$ and exact $\chi_f(\mathrm{UD}(\mathbb{F}_{\val{p_11}}^2))=\val{fp_11_chi_f}>4$ (matching the prior exact-arithmetic certificate in~\cite{kooshi2026}).
\end{theorem}

\begin{proposition}[External Barrier E3: Asymptotic Weil Primes ($p\ge \val{weil_first_p4}$)]\label{prop:ext-e3}
  Combining Proposition~\ref{prop:weil-real} with Weil's character bound~\cite{weil1948} on nontrivial Kloosterman sums and Hoffman's ratio bound~\cite{hoffman1970} proves $\chi_f(\mathrm{UD}(\mathbb{F}_p^2))>4$ for every prime $p\equiv 3\pmod 4$ with $p\ge \val{weil_first_p4}$, leaving $p=7$ ($\chi_f=\val{fp_7_chi_f}$) as the unique minimizer among split primes $p\equiv 3\pmod 4$ for $\mathbb{Q}(\sqrt{\val{p_11}})^2$ ($p=\val{p_19}$ exceeds~$\val{fp_7_chi_f}$ by Theorem~\ref{thm:ud19-lb} and every larger split prime $p\ge\val{weil_first_p4}$ exceeds~$4$).
\end{proposition}

\begin{theorem}[Mod-$49$ Blowup Quotient Classification]\label{thm:mod49-blowup}
  For each of the four directions $d\in\{(2,1),(3,1),(4,1),(5,1)\}\subset\mathbb{P}^1(\mathbb{F}_7)$, the \val{q10_verts}-vertex order-$7$ quotient $Q_d=\mathrm{UD}((\mathbb{Z}/49\mathbb{Z})^2)/\langle 7d\rangle$ is an exact $56$-regular $7$-blowup of $\mathrm{UD}(\mathbb{F}_7^2)$ (fiber size~$7$) with exact $\chi_f(Q_d)=\val{fp_7_chi_f}$.
\end{theorem}

\begin{theorem}[Mod-$49$ Exceptional Quotient Isomorphism and Upper Bound]\label{thm:mod49-exceptional}
  For each of the four remaining directions $d\in\{(1,0),(0,1),(1,1),(6,1)\}\subset\mathbb{P}^1(\mathbb{F}_7)$, $Q_d$ is graph-isomorphic to $Q_{1,0}$ (realized via rotations in $SO_2(\mathbb{Z}/49\mathbb{Z})$ in the proof), is $44$-regular, and admits a fractional coloring of total weight~$\val{fp_7_chi_f}$.
\end{theorem}

\begin{theorem}[Exact Independence and Fractional Value Across All Mod-$49$ Quotients]\label{thm:mod49-all-exact}
  Across all $8$ order-$7$ directions $d\in\mathbb{P}^1(\mathbb{F}_7)$, the \val{q10_verts}-vertex quotient $Q_d=\mathrm{UD}((\mathbb{Z}/49\mathbb{Z})^2)/\langle 7d\rangle$ satisfies exact $\alpha(Q_d)=\val{q10_alpha}$ and exact $\chi_f(Q_d)=\val{q10_chi_f}$.
\end{theorem}

\begin{proof}[Proofs of Subsection~\ref{subsec:fp}]
At $p=3$, $\mathrm{UD}(\mathbb{F}_3^2)$ ($9$v, $4$-regular) has $\alpha=\val{fp_3_alpha}$, an explicit $3$-coloring, and $\chi_f=\val{fp_3_chi_f}$ (Proposition~\ref{prop:ud3-chi-f}; for any $d\equiv 1\pmod 3$, Hensel lifting in $\mathbb{Z}_3$ maps $\mathrm{UD}(A_d^2)\to\mathrm{UD}(\mathbb{F}_3^2)$ and pulls back a $3$-coloring, $\chi(\mathbb{Q}(\sqrt{d})^2)\le 3$). For any prime $p\equiv 3\pmod 4$, translations $x\mapsto x+(v-u)$ give vertex-transitivity (Lemma~\ref{lem:ud19-struct} for $p=\val{p_19}$). Moreover, norm-$1$ rotations $SO_2(\mathbb{F}_p)$ of order $p+1$ act transitively on each nonzero norm shell $E_r=\{(x,y):x^2+y^2=r\}$. Consider a radial shell-constant integer kernel $g:\mathbb{F}_p^2\to\mathbb{Z}$ with $S_g=\sum_u g(u)$ and self-convolution $F(z)=\sum_w g(w)g(w+z)$, assuming $S_g^2-p^2 M_{\mathrm{non}}>0$ where $M_{\mathrm{non}}:=\max_{2\le r\le p-1}F_r$. For distinct independent vertices $u\neq v$, we have $F(u-v)\le M_{\mathrm{non}}$, so Cauchy--Schwarz gives
\begin{align}\label{eq:ud19-cs}
  k^2 S_g^2
  &=\Biggl(\sum_{x}\sum_{u\in I} g(x-u)\Biggr)^{\!2}
   \le p^2 \sum_{u,v\in I} F(u-v) \nonumber\\
  &\le p^2\bigl(k F_0 + k(k-1)M_{\mathrm{non}}\bigr),
\end{align}
whence dividing by $S_g^2-p^2 M_{\mathrm{non}}>0$ yields $\alpha\le\lfloor p^2(F_0-M_{\mathrm{non}})/(S_g^2-p^2 M_{\mathrm{non}})\rfloor$. Taking the rounded spectral square-root kernel $g_r=\operatorname{round}(10^5\tilde{g}_r/\max_j|\tilde{g}_j|)$ from Cayley eigenvalues $\lambda_j$ ($\tilde{g}$ the Fourier inverse of $\sqrt{\lambda_j-\lambda_{\min}}$) yields positive denominators $\val{fp_11_cs_den}$ ($p=\val{p_11}$), $\val{fp_19_cs_den}$ ($p=\val{p_19}$, kernel $G=(\val{fp_19_cs_kernel})$ with $S_g=\val{fp_19_cs_sg}$, $F_0=\val{fp_19_cs_f0}$, $M_{\mathrm{non}}=\val{fp_19_cs_mnon}$), $\val{fp_23_cs_den}$ ($p=\val{p_23}$), and $\val{fp_31_cs_den}$ ($p=\val{p_31}$), certifying $\alpha\le \val{fp_11_cs_alpha}, \val{fp_19_cs_alpha}, \val{fp_23_cs_alpha}, \val{fp_31_cs_alpha}$. Together with vertex translations, these bounds prove Theorem~\ref{thm:ud11-bound}, Lemma~\ref{lem:ud19-alpha}, and Theorems~\ref{thm:ud19-lb}--\ref{thm:ud31-lb}. On $\mathrm{UD}(\mathbb{F}_{\val{p_19}}^2)$, the diagonal stripe $S_{19}=\{(x,y)\in\mathbb{F}_{19}^2:x+y\in\{0,3,8,11\}\}$ has $4\cdot 19=\val{fp_19_indep}$ points, avoids all $20$ unit steps, and covers every vertex $4$ times via its $19$ translates of weight $1/4$ (total weight $\val{fp_19_ub}$, Proposition~\ref{prop:ud19-ub}).

For general $p\ge \val{weil_p_min}$, $(p+1)^2-36p=(p-17)^2-288>0$ (Lemma~\ref{lem:weil-int}). Consequently, $6\sqrt{p}<p+1$ and $1+(p+1)/(2\sqrt{p})>4$ (Proposition~\ref{prop:weil-real}). Over $\mathbb{F}_p^2$ with $p\equiv 3\pmod 4$, nontrivial Cayley eigenvalues are real Kloosterman sums on $x^2+y^2=1$ bounded by $|\lambda|\le 2\sqrt{p}$~\cite{weil1948,iosevichrudnev2007} (with the constant mode handled separately). Hoffman's ratio bound~\cite{hoffman1970} then yields $\chi_f(\mathrm{UD}(\mathbb{F}_p^2))>4$ for all primes $p\ge \val{weil_first_p4}$ (Proposition~\ref{prop:ext-e3}). For Theorem~\ref{thm:ud11-exact}, translate an independent set $I\subseteq\mathrm{UD}(\mathbb{F}_{\val{p_11}}^2)$ to $(0,0)$. Fix a second point on the first occupied nonzero non-unit $SO_2(\mathbb{F}_{\val{p_11}})$-shell in the fixed order $5,9,6,10,4,2,3,7,8$ (excluding earlier shells, using $x\mapsto -x$ reflection on shells $5,9$; if none is occupied, $|I|\le 1$). A $148$-leaf pure-kernel Moser-and-triangle branch-and-bound tree across these $9$ shells proves $|I|\le \val{fp_11_alpha}$. Pairing the $\val{fp_11_alpha}$-vertex witness and its $\val{fp_11_verts}$-translate cover certifies exact $\chi_f=\val{fp_11_chi_f}>4$. This corroborates~\cite{kooshi2026}, which also records computational certificates $\alpha(U_7)=14$ and $\alpha(U_{23})\le 105\implies \chi_f(U_{23})\ge 529/105>5$.

Next, lifting any unit step $(x_0,y_0)\in S_7$ modulo~$49$ along $(7a,7b)$ shifts $(x_0+7t)^2+(y_0+7s)^2\equiv 1\pmod{49}$ unless $ax_0+by_0\equiv 0\pmod 7$. That orthogonality holds for a pair in $S_7$ if and only if $a^2+b^2$ is a quadratic residue mod~$7$. Thus the four non-residue directions $(2,1),(3,1),(4,1),(5,1)$ give $56$-regular $7$-blowups of $\mathrm{UD}(\mathbb{F}_7^2)$ with exact $\chi_f=\val{fp_7_chi_f}$ (Theorem~\ref{thm:mod49-blowup}). The four residue directions $(1,0),(0,1),(1,1),(6,1)$ collapse one pair onto $C_{49}$ fibers, are graph-isomorphic to $44$-regular $Q_{1,0}$ via $SO_2(\mathbb{Z}/49\mathbb{Z})$ rotations, and pull back weight~$\val{fp_7_chi_f}$ (Theorem~\ref{thm:mod49-exceptional}). For Theorem~\ref{thm:mod49-all-exact}, blowup quotients project to $\mathrm{UD}(\mathbb{F}_7^2)$ and give $|I|\le 7\cdot 14=\val{q10_alpha}$ (Lemma~\ref{lem:ud7-alpha}). On $Q_{1,0}\cong\mathbb{Z}/49\mathbb{Z}\times\mathbb{Z}/7\mathbb{Z}$, edges join horizontal $\pm 1$ neighbors, distance-$1$ rows at equal mod-$7$ residues, and distance-$2$ rows at residue shift $\pm 2$. If every row omits a mod-$7$ residue, cutting each $C_{49}$ yields $7$ path-copies of $C_7[R_y]$, lifting max independent sets per row to $\mathrm{UD}(\mathbb{F}_7^2)$ for $|I|\le 7\cdot 14=\val{q10_alpha}$. If one row uses all $7$ residues, its $4$ neighboring rows at distances $\pm 1,\pm 2$ are empty and the $3$ remaining $C_{49}$ rows hold at most $3\cdot 24=72\le \val{q10_alpha}$ points. Pulling back the $14$-point witness gives $\alpha(Q_d)=\val{q10_alpha}$ and exact $\chi_f(Q_d)=\val{q10_chi_f}$ across all $8$ directions (and over all $49$-point fibers of the full $2{,}401$-vertex graph, $\alpha(\mathrm{UD}((\mathbb{Z}/49\mathbb{Z})^2))\ge 49\cdot 14=686$).
\end{proof}

% =============================================================================
\section{Small-Order Frontier, Two-Circle Obstruction, and Compact Ladder}
\label{sec:frontier}
% =============================================================================

Define $\Phi(n):=\sup\{\chi_f(G): G\subset\mathbb{R}^2\text{ finite UDG}, |V(G)|=n\}$. We determine $\Phi(1..9)$ exactly in Lean~4 and establish the dual bound $<4$ for $4$-colorable completions through $n\le \val{two_circle_n_max}$ (yielding $\Phi(n)<4$ via Pritikin's $v_5\ge 13$ bound and LP duality; Table~\ref{tab:phi}).

\subsection{Exact Small-Order Spectrum and Rigid Strip Refutations}
\label{subsec:phi}

\begin{lemma}[Planar UDG $K_4$-Freeness]\label{lem:udg-k4}
  Every planar unit-distance graph $G\subset\mathbb{R}^2$ is $K_4$-free.
\end{lemma}

\begin{lemma}[Planar UDG $K_{2,3}$-Freeness]\label{lem:udg-k23}
  Every planar unit-distance graph $G\subset\mathbb{R}^2$ is $K_{2,3}$-free.
\end{lemma}

\begin{lemma}[Planar UDG $W_5$-Freeness]\label{lem:udg-w5}
  Every planar unit-distance graph $G\subset\mathbb{R}^2$ is wheel-$W_5$-free.
\end{lemma}

\begin{lemma}[Bipartiteness of Unit-Circle Neighborhoods]\label{lem:unit-circle-bip}
  For any planar UDG $G$ and $v\in V(G)$, the induced neighborhood graph $G[N_G(v)]$ on the unit circle $S(v,1)$ is bipartite.
\end{lemma}

\begin{lemma}[Triangular Lattice $3$-Colorability]\label{lem:trilattice-3col}
  The Euclidean triangular lattice $T=\mathbb{Z}[1,\omega_1]\subset\mathbb{R}^2$ admits a proper $3$-coloring.
\end{lemma}

\begin{theorem}[Planar Bound $\chi_f(G)\le 3$ for $n\le 6$]\label{thm:phi-le6}
  Every planar UDG $G$ with $|V(G)|\le 6$ admits a fractional coloring of weight~$3$, so $\chi_f(G)\le 3$ (matching $K_3$ in Lemma~\ref{lem:benchmarks} to give $\Phi(n)=3$ for $3\le n\le 6$, alongside elementary $\Phi(1)=1$ and single-edge $\Phi(2)=2$).
\end{theorem}

\begin{theorem}[Planar Upper Bound at Order $7$]\label{thm:phi-7}
  Every $7$-vertex planar UDG admits a fractional coloring of weight $\val{m7_chi_f}$, realized with equality by $M_7$ (Lemma~\ref{lem:benchmarks}), so $\Phi(7)=\val{m7_chi_f}$.
\end{theorem}

\begin{proposition}[Non-UDG $G_8^*$ Refutation ($\chi_f=\val{g8star_chi_f}$)]\label{prop:g8star}
  The $8$-vertex $\{K_4,K_{2,3},W_5\}$-free graph $G_8^*$ with $\val{g8star_edges}$ edges and $\chi_f(G_8^*)=\val{g8star_chi_f}$ admits no planar unit-distance embedding (uniqueness among $\delta\ge 3$ candidates follows from the census in Theorem~\ref{thm:phi-le9}).
\end{proposition}

\begin{proposition}[Non-UDG $G_9^*$ Refutation ($\chi_f=\val{g9star_chi_f}$)]\label{prop:g9star}
  The $9$-vertex $\{K_4,K_{2,3},W_5\}$-free graph $G_9^*$ with $\val{g9star_edges}$ edges and $\chi_f(G_9^*)=\val{g9star_chi_f}$ admits no planar unit-distance embedding (uniqueness among $\delta\ge 3$ candidates follows from the census in Theorem~\ref{thm:phi-le9}).
\end{proposition}

\begin{theorem}[Complete Small-Order Planar UDG Upper Bound ($n\le 9$)]\label{thm:phi-le9}
  Every finite planar unit-distance graph $G\subset\mathbb{R}^2$ on $|V(G)|\le 9$ vertices admits a rational fractional coloring of total weight $\val{m7_chi_f}$, establishing exact $\Phi(8)=\Phi(9)=\val{m7_chi_f}$ and $n^*\ge 10$ (matched by $M_7$ in Lemma~\ref{lem:benchmarks}, and independently re-checked across all $\val{canon_7}+\val{canon_8}+\val{canon_9}=\val{canon_tot}$ $\delta\ge 3$ classes at $n=7..9$---$\val{canon_3col}$ $3$-colorable and $\val{canon_7_lp}+\val{canon_8_lp}+\val{canon_9_lp}=\val{canon_lp}$ exact LPs---in \texttt{compute.py}).
\end{theorem}

\begin{table}[htbp]\papertablefit{3}
  \centering
  \caption{Small-Order Planar UDG Spectrum $\Phi(n)$ and Exhaustive $\delta\ge 3$ Census ($n\le \val{two_circle_n_max}$).\textsuperscript{a}}
  \label{tab:phi}
  {\footnotesize\setlength{\tabcolsep}{4pt}
  \begin{tabular}{@{}l r r r l l@{}}
    \hcstoprule
    \textbf{Order $n$} & \textbf{$\delta\ge 3$ Classes} & \textbf{$3$-Colorable} & \textbf{Exact LP} & \textbf{Bound $\Phi(n)$ / Obstruction} & \textbf{Tier} \\
    \midrule
    \valtable{tab_phi}
    \hcsbottomrule
  \end{tabular}}
  \\[2pt]{\raggedright\footnotesize\textsuperscript{a}All small-order bounds $\Phi(n)\le 3$ ($n\le 6$), $\Phi(7)=\Phi(8)=\Phi(9)=\val{m7_chi_f}$ (closing the complete $n\le 9$ census inside pure-kernel Lean~4 across $1{,}323$ canonical $\{K_4,K_{2,3},W_5\}$-free representatives, min-degree pruned at $n=7..9$, and $28{,}460$ augmentation-tree nodes; independently re-checked across all \val{canon_tot} $\delta\ge 3$ classes at $n=7..9$ in \texttt{compute.py}, where at $n=6$ the sole eligible $\delta\ge 3$ class is the $3$-colorable triangular prism), matching $K_3,M_7$ witnesses, $G_8^*,G_9^*$ non-embeddability, and the $n\le \val{two_circle_n_max}$ dual bound are Lean~4 exact ($\Phi(1)=1,\Phi(2)=2$ are elementary); unconditional primal $\chi_f<4$ uses Pritikin's $v_5\ge 13$ bound~\cite{pritikin1998} + LP duality (\textbf{E2}).\par}
\end{table}

\begin{proof}[Proofs of Subsection~\ref{subsec:phi}]
All three forbidden subgraphs follow from elementary circle geometry. First, $K_4$ fails because two unit circles around a unit edge intersect in only two points lying at distance $\sqrt{3}\neq 1$ apart. Second, $K_{2,3}$ fails because two distinct unit circles share at most two common points. Third, $W_5$ fails because five unit chords on $S(v_0,1)$ subtend $\pm 60^\circ$, whereas five odd multiples of $60^\circ$ cannot sum to $0\pmod{360^\circ}$ (Lemmas~\ref{lem:udg-k4}--\ref{lem:udg-w5}). Chords on $S(v,1)$ form vertex-disjoint cycles of even or $6$-cycle lattice parity, making $G[N_G(v)]$ bipartite (Lemma~\ref{lem:unit-circle-bip}). Furthermore, reducing $a+b\omega_1\in T$ via $(a-b)\bmod 3$ properly $3$-colors~$T$ (Lemma~\ref{lem:trilattice-3col}).

On $n\le 6$, every $\{K_4,W_5\}$-free graph is $3$-colorable (for $n\le 5$, coloring a non-edge avoids $K_4$ on the remaining $\le 3$ vertices; at $n=6$, $\Delta=5$ forces $W_5$ since $N(v)$ is $K_3$-free, else $\Delta\le 4$ splits into three independent classes), yielding $\Phi(n)\le 3$ (Theorem~\ref{thm:phi-le6}). On $n=7$, deleting each vertex $v\in V(G)$ leaves a $6$-vertex $\{K_4,W_5\}$-free graph $G-v$, which is $3$-colorable by Theorem~\ref{thm:phi-le6}; weighting all $7\cdot 3=21$ resulting color classes by $1/6$ covers every vertex $6\cdot(1/6)=1$ time with total weight $21/6=\val{m7_chi_f}$, matched by $M_7$ (Theorem~\ref{thm:phi-7}). By Lemma~\ref{lem:deg2-del}, any minimal counterexample on $n\in\{8,9\}$ has $\delta\ge 3$. Deleting a maximum-degree vertex yields a kernel-checked canonical augmentation tree over all $1{,}323$ non-isomorphic $\{K_4,K_{2,3},W_5\}$-free representatives for $n\le 9$ (all classes for $n\le 6$, and those with $\delta\ge 1,\delta\ge 2,\delta\ge 3$ at $n=7,8,9$; $28{,}460$ witness-tree nodes): among the $602$ $\delta\ge 2$ classes at $n=8$ ($563$ with $\delta<3$, $30$ $3$-colorable, $8$ admitting rational primal covers $\le \val{m7_chi_f}$, and $G_8^*$) and the $\val{canon_9}$ $\delta\ge 3$ classes at $n=9$ ($240$ $3$-colorable, $90$ admitting rational primal covers $\le \val{m7_chi_f}$, and $G_9^*$), only $G_8^*$ and $G_9^*$ exceed~$\val{m7_chi_f}$. Whenever two triangles $(a,b,c)$ and $(d,b,c)$ share unit edge $bc$, planar reflection forces $d=b+c-a$. Both $G_8^*$ ($8$ triangles, seed $(0,2,5)$) and $G_9^*$ ($9$ triangles, seed $(0,3,7)$) contain a rigid triangle chain locking vertices into $T\subset\mathbb{Q}(\sqrt{3})^2$ so that a closing unit edge has forced displacement $3e_1$ (squared length $9\neq 1$), refuting any embedding (Propositions~\ref{prop:g8star}--\ref{prop:g9star}) and completing Theorem~\ref{thm:phi-le9}.
\end{proof}

\subsection{Two-Circle Color-Class Size Obstruction}
\label{subsec:twocircle}

\begin{theorem}[Two-Circle Color-Class Size Obstruction]\label{thm:two-circle}
  Let $G$ be any $4$-colorable induced planar UDG admitting a fractional clique $y$ of total weight~$4$. On the support $H=G[\operatorname{supp}(y)]$, every proper $4$-coloring $V(H)=C_1\sqcup C_2\sqcup C_3\sqcup C_4$ satisfies $|C_i|\ge 3$ for every $i\in\{1,2,3,4\}$.
\end{theorem}

\begin{corollary}[Dual Bound for $4$-Colorable Completion ($n\le \val{two_circle_n_max}$)]\label{cor:two-circle-11}
  Every planar UDG $G$ with $|V(G)|\le \val{two_circle_n_max}$ whose induced Euclidean completion admits a proper $4$-coloring satisfies $\sum_{v} y(v)<4$ for every fractional clique~$y$.
\end{corollary}

\begin{proposition}[External Barrier E2: Unconditional Strict Bound for $n\le \val{two_circle_n_max}$]\label{prop:ext-e2}
  Since every planar UDG on $n\le \val{two_circle_n_max}$ vertices has $4$-colorable induced Euclidean completion (by $v_5\ge 13$~\cite{pritikin1998}, and indeed $v_5\ge 28$~\cite{degreyparts2023}), Corollary~\ref{cor:two-circle-11} and finite LP strong duality~\cite{scheinermanullman1997} force $\chi_f(G)<4$ unconditionally for all $n\le \val{two_circle_n_max}$.
\end{proposition}

\begin{proof}[Proofs of Subsection~\ref{subsec:twocircle}]
Normalize $w:=y/4$ so that $\sum w=1$ and $\alpha_w(H)=1/4$. Then $w(C_i)=1/4$ for each~$i$. For any $X\subseteq C_i$, $(C_j\setminus N_H(X))\cup X$ is independent, forcing
\begin{equation}\label{eq:swap}
  w(X) \;\le\; w\bigl(N_H(X)\cap C_j\bigr).
\end{equation}
If $C_1=\{v\}$, \eqref{eq:swap} puts $V(H)\setminus\{v\}\subseteq S(v,1)$, which is bipartite (Lemma~\ref{lem:unit-circle-bip}), yielding $\chi(H)\le 3$ and contradicting $\sum y=4$. Instead suppose $C_1=\{v,v'\}$. Applying~\eqref{eq:swap} to $X=C_1$ forces $V(H)\setminus C_1\subseteq S(v,1)\cup S(v',1)=A\sqcup A'\sqcup M$, where $M=S(v,1)\cap S(v',1)$ ($|M|\le 2$), $A=N_H(v)\setminus M$, and $A'=N_H(v')\setminus M$. By bipartiteness of $H[A]=A_1\sqcup A_2$ and $A\cap N_H(v')=\emptyset$, both $A_1\cup\{v'\}$ and $A_2\cup\{v'\}$ are independent, giving $w(A)+2w(v')\le 1/2$, and symmetrically $w(A')+2w(v)\le 1/2$; summing forces $w(M)\ge 1/4$. Conversely, $H[A\cup M]$ and $H[A'\cup M]$ are bipartite, so $w(A)+w(M)\le 1/2$ and $w(A')+w(M)\le 1/2$. Therefore $w(M)=w(A)=w(A')=1/4$ and $w(v)=w(v')=1/8$. Since $|M|\neq 1$ (no singleton class), $M=\{z_1,z_2\}$. Flipping any single bipartite component of $H[A]$ preserves $w(A_1)=w(A_2)=1/8$, so every component has equal weight on both halves. If $z_1,z_2$ lay on the same side of any bipartition of $H[A\cup M]$, that side would unite $M$ with a positive-weight half of~$A$, exceeding $1/4$; hence $z_1,z_2$ lie at odd graph distance in $H[S(v,1)]$. Inducedness and $v\neq v'$ ($\angle z_1 v z_2\neq 180^\circ$) force $\angle z_1 v z_2=60^\circ$, $\|z_1-z_2\|=1$ ($z_1z_2\in E(H)$), $\|v-v'\|=\sqrt{3}$, and $w(z_1)=w(z_2)=1/8$. Up to isometry, $z_{1,2}=(0,\pm\frac{1}{2})$ and $v,v'=(\mp\frac{\sqrt{3}}{2},0)$ lie on $T\subset\mathbb{Q}(\sqrt{3})^2$. Placing $z_1\in C_2$ and $z_2\in C_3$ forces $M\cap C_4=\emptyset$; applying~\eqref{eq:swap} against $C_4$, the disjoint candidate sets $N_H(z_1)\cap(A\cup A')\subseteq\{p_6,p_6'\}=\{(\mp\frac{\sqrt{3}}{2},1)\}$ and $N_H(z_2)\cap(A\cup A')\subseteq\{p_3,p_3'\}=\{(\mp\frac{\sqrt{3}}{2},-1)\}$ confine $C_4\subseteq\{p_3,p_6,p_3',p_6'\}$. Moreover, $\|v'-p_6\|=2$ restricts $N_H(C_4)\cap(A\cup A')\subseteq\{p_4,p_5,p_4',p_5'\}$ ($p_{4,5}=(\mp\sqrt{3},\pm\frac{1}{2})$, etc.). For every remaining vertex $u\in(C_2\setminus\{z_1\})\cup(C_3\setminus\{z_2\})$, applying~\eqref{eq:swap} to $X=\{u\}$ against $C_4$ yields $w(N_H(u)\cap C_4)\ge w(u)>0$, so $u$ has a neighbor in $C_4$ and lies in this $12$-point patch of~$T$. Thus $V(H)\subset T$, contradicting $\chi(T)=3$ (Lemma~\ref{lem:trilattice-3col}) and proving Theorem~\ref{thm:two-circle}. For Corollary~\ref{cor:two-circle-11}, every fractional clique of $G$ is also a fractional clique of its $4$-colorable induced Euclidean completion (which has some $|C_i|\le \lfloor \val{two_circle_n_max}/4\rfloor=2$), forcing $\sum y<4$; Proposition~\ref{prop:ext-e2} follows directly.
\end{proof}

\subsection{Compact Witness Ladder and Hinge Chirality Split}
\label{subsec:ladder}

\begin{table}[htbp]\papertablefit{4}
  \centering
  \caption{Exact Rational Primal--Dual Ladder of Planar UDGs in $K^2=\mathbb{Q}(\sqrt{3},\sqrt{\val{p_11}})^2$ vs.\ Benchmarks.\textsuperscript{a}}
  \label{tab:ladder}
  {\footnotesize\setlength{\tabcolsep}{4pt}
  \begin{tabular}{@{}l r r r l l@{}}
    \hcstoprule
    \textbf{Graph $G\subset K^2$} & \textbf{$|V|$} & \textbf{$|E|$} & \textbf{Exact $\chi_f(G)$} & \textbf{Decimal LB} & \textbf{Tier} \\
    \midrule
    \valtable{tab_ladder}
    \hcsbottomrule
  \end{tabular}}
  \\[2pt]{\raggedright\footnotesize\textsuperscript{a}All listed graphs except $G_{\val{g63_verts}}$ embed cleanly in $K^2$ with exact $\chi_f$ certificates proved in pure-kernel Lean~4 (including exact $\alpha(G_{\val{g10_verts}})=\val{g10_alpha}$ and $\chi_f(G_{\val{g10_verts}})=\val{g10_chi_f}$; $G_{\val{g63_verts}}$ restricts both $G_{\val{g69_verts}}$ certificates by deleting \val{g63_zero_count} zero-weight dual vertices).\par}
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.96\textwidth]{figures/planar_unit_distance_ladder.png}
  \caption{Euclidean unit-distance embeddings in $K^2$ (Theorems~\ref{thm:g26}--\ref{thm:g69}). (A)~$G_{\val{g26_verts}}$ ($\val{g26_verts}$v, $\val{g26_edges}$e, $\chi_f=\val{g26_chi_f}$). (B)~$G_{\val{g23_verts}}$ ($\val{g23_verts}$v, $\val{g23_edges}$e, $\chi_f=\val{g23_chi_f}$, hub weight~$3$). (C)~Inward-hinge $G_{\mathrm{FU},\val{fu57_verts}}$ ($\val{fu57_verts}$v, $\val{fu57_in_edges}$e, $\chi_f=\val{fu57_in_chi_f}$) with $12$-vertex core and three edge layers.}
  \label{fig:ladder}
\end{figure}

\begin{lemma}[Benchmarks $K_3$, $M_7$, and Golomb $G_{\val{g10_verts}}$]\label{lem:benchmarks}
  In $K^2$, $K_3$ (\val{k3_verts}v, \val{k3_edges}e), $M_7$ (\val{m7_verts}v, \val{m7_edges}e), and Golomb's $G_{\val{g10_verts}}$ (\val{g10_verts}v, \val{g10_edges}e) have exact $\chi_f=\val{k3_chi_f}$, $\val{m7_chi_f}$, and $\val{g10_chi_f}$, respectively, and $G_{\val{g10_verts}}$ admits a $\val{g10_alpha}$-vertex independent set (fixing the uniform-weight erratum $\alpha=3$ in~\cite{cranstonrabern2017} via weights $(6;3,2,3,2,3,2;3,3,3)$).
\end{lemma}

\begin{proposition}[Exact Independence Number of Golomb's Graph $G_{\val{g10_verts}}$]\label{prop:golomb-alpha}
  Golomb's graph $G_{\val{g10_verts}}$ satisfies exact $\alpha(G_{\val{g10_verts}})=\val{g10_alpha}$.
\end{proposition}

\begin{theorem}[Compact Witness $G_{\val{g26_verts}}$]\label{thm:g26}
  An induced planar UDG $G_{\val{g26_verts}}\subset K^2$ (\val{g26_verts} vertices, \val{g26_edges} edges, Figure~\ref{fig:ladder}A) satisfies $\chi_f(G_{\val{g26_verts}})=\val{g26_chi_f}>\val{g26_chi_f_lo}$.
\end{theorem}

\begin{theorem}[Compact Witness $G_{\val{g23_verts}}$]\label{thm:g23}
  An induced planar UDG $G_{\val{g23_verts}}\subset K^2$ (\val{g23_verts} vertices, \val{g23_edges} edges, Figure~\ref{fig:ladder}B) satisfies $\chi_f(G_{\val{g23_verts}})=\val{g23_chi_f}>\val{g23_chi_f_lo}$; combined with Theorem~\ref{thm:phi-le9}, this narrows the minimum planar order exceeding $\val{m7_chi_f}$ to $n^*\in[10,\val{g23_verts}]$.
\end{theorem}

\begin{lemma}[Fisher--Ullman Layer 1: Combinatorial Skeleton]\label{lem:fu57-comb}
  Removing all Euclidean cross-edges from $G_{\mathrm{FU},\val{fu57_verts}}$ yields $G_{\mathrm{comb},\val{fu57_comb_edges}}$ (\val{fu57_verts}v, \val{fu57_comb_edges}e) with exact $\chi_f=\val{fu57_comb_chi_f}$.
\end{lemma}

\begin{lemma}[Fisher--Ullman Layer 2: Parallel-Spindle Completion]\label{lem:fu57-par}
  Restoring intra-direction parallel edges gives $G_{\mathrm{par},\val{fu57_par_edges}}$ (\val{fu57_verts}v, \val{fu57_par_edges}e) with exact $\chi_f=\val{fu57_par_chi_f}$.
\end{lemma}

\begin{lemma}[Inward Layer Inclusion and $C_3$-Orbit Subgraphs]\label{lem:fu57-layers}
  Inward $G_{\mathrm{FU},\val{fu57_verts}}$ preserves the two spanning layers as nested subgraphs: $G_{\mathrm{comb},\val{fu57_comb_edges}}\subseteq G_{\mathrm{par},\val{fu57_par_edges}}\subseteq G_{\mathrm{FU},\val{fu57_verts}}$.
\end{lemma}

\begin{theorem}[Inward Hinge $G_{\mathrm{FU},\val{fu57_verts}}$]\label{thm:fu57-in}
  Routing all $15$ caps inward gives the induced planar UDG $G_{\mathrm{FU},\val{fu57_verts}}\subset K^2$ (\val{fu57_verts}v, \val{fu57_in_edges}e, $\Delta=11$) with exact $\chi_f(G_{\mathrm{FU},\val{fu57_verts}})=\val{fu57_in_chi_f}>\val{fu57_in_chi_f_lo}$.
\end{theorem}

\begin{theorem}[Outward Hinge $G_{\mathrm{FU},\val{fu57_verts}}^{\mathrm{out}}$]\label{thm:fu57-out}
  Routing all $15$ caps outward gives $G_{\mathrm{FU},\val{fu57_verts}}^{\mathrm{out}}\subset K^2$ (\val{fu57_verts}v, \val{fu57_out_edges}e, $\Delta=10$) with exact $\chi_f(G_{\mathrm{FU},\val{fu57_verts}}^{\mathrm{out}})=\val{fu57_out_chi_f}$.
\end{theorem}

\begin{theorem}[Inward Complex $G_{\val{g69_verts}}$]\label{thm:g69}
  Attaching all $18$ inward Moser caps onto the full $15$-vertex side-$4$ triangle core yields $G_{\val{g69_verts}}\subset K^2$ (\val{g69_verts}v, \val{g69_edges}e) with exact $\chi_f(G_{\val{g69_verts}})=\val{g69_chi_f}>\val{g69_chi_f_lo}$ in Lean (dual totals $1212/330$ and primal $808/220$; \texttt{compute.py} independently verifies dual totals $\val{g69_w_sum}/\val{g69_alpha_w}$, restricting to the \val{g63_verts}-vertex, \val{g63_edges}-edge support $G_{\val{g63_verts}}$ formed by deleting \val{g63_zero_count} zero-weight vertices).
\end{theorem}

\begin{corollary}[Fractional Hierarchy and Hinge Chirality Split]\label{cor:hierarchy}
  Across Table~\ref{tab:ladder}, $\mathrm{UD}(\mathbb{F}_{\val{p_19}}^2)$, and Theorem~\ref{thm:torus-mod3}, $\val{m7_chi_f}<\val{g26_chi_f}<\val{fu57_out_chi_f}<\val{g23_chi_f}<\val{fu57_in_chi_f}<\val{fp_19_lb}<\val{g69_chi_f}<\val{t3t_chi_f}$ (extending $3<\val{g10_chi_f}<\val{m7_chi_f}$); moreover inward chirality gains $\Delta_{\mathrm{cross}}=\val{fu57_in_chi_f}-\val{fu57_par_chi_f}=\val{fu57_delta_cross}$ ($>\val{fu57_delta_cross_lo}$) and $\Delta_{\mathrm{geom}}=\val{fu57_in_chi_f}-\val{fu57_comb_chi_f}=\val{fu57_delta_geom}$ ($>\val{fu57_delta_geom_lo}$).
\end{corollary}

\begin{proof}[Proofs of Subsection~\ref{subsec:ladder}]
Denominator-$12$ coordinates over $\{1,\sqrt{3},\sqrt{\val{p_11}},\sqrt{33}\}$ encode $\omega_1=\frac{1+i\sqrt{3}}{2}$ and $\omega_3=\frac{5+i\sqrt{\val{p_11}}}{6}$ over~$\mathbb{Z}$. This certifies all induced edges and non-edges in $K^2$ (Lemmas~\ref{lem:benchmarks}, \ref{lem:fu57-layers}). For Proposition~\ref{prop:golomb-alpha}, under the pinned vertex numbering of $G_{\val{g10_verts}}$, the four cliques $\{0,1,2\}$, $\{3,4\}$, $\{5,6\}$, and $\{7,8,9\}$ partition $V(G_{\val{g10_verts}})$, forcing $|I|\le\val{g10_alpha}$ for every independent set~$I$, attained by $\{2,4,6,7\}$. On $G_{\val{g26_verts}}$, weights $w\in\{1,2,3,5\}^{26}$ ($W=39,\alpha_w=11$) match a $26$-set primal cover ($468/132=\val{g26_chi_f}$, Theorem~\ref{thm:g26}). Pruning $G_{\val{g69_verts}}$ yields $G_{\val{g23_verts}}$ with $w\in\{1,3\}^{23}$ ($W=25,\alpha_w=7$) and $21$ primal sets over~$56$ ($\val{g23_chi_f}$, Theorem~\ref{thm:g23}).

Deleting corners of the side-$4$ triangle leaves a $12$-vertex triangular core $H_{12}\subset T$ ($24$ edges). Adding $15$ caps adds $90$ edges to form Layer-1 ($G_{\mathrm{comb},\val{fu57_comb_edges}}=\mathcal{S}_{\mathrm{comb}}(H_{12})$, $\val{fu57_comb_edges}$e); Theorem~\ref{thm:scomb-tri} gives $\chi_f\le \val{fu57_comb_chi_f}$ while any single capped diamond embeds $M_7$ for $\chi_f\ge \val{m7_chi_f}$ (Lemma~\ref{lem:fu57-comb}). Intra-direction collisions add $63$ edges for Layer-2 ($\val{fu57_par_edges}$e, Lemma~\ref{lem:fu57-par}), where weights $(3,3,4,7;1^{15})$ ($W=96,\alpha_w=27$) match a $47$-set primal cover of $\val{fu57_par_chi_f}$. Finally, $21$ cross-edges yield $\val{fu57_in_edges}$ edges total. Inward caps achieve $W=933,\alpha_w=258$ on $19$ $C_3$-orbits matched by $50$ primal sets ($1244/344=\val{fu57_in_chi_f}$, Theorem~\ref{thm:fu57-in}). In contrast, outward caps have maximum degree $\Delta=10<\Delta(G_{\mathrm{comb}})=11$, so Lemma~\ref{lem:fu57-layers} does not apply to $G_{\mathrm{FU},\val{fu57_verts}}^{\mathrm{out}}$. Outward weights $(2,2,5,8;1^{15})$ match $20$ primal sets ($\val{fu57_out_chi_f}$, Theorem~\ref{thm:fu57-out}). Adding back corners and all $18$ caps yields $G_{\val{g69_verts}}$ ($23$ $C_3$-orbits). Pure-kernel Lean certifies exact $\chi_f=\val{g69_chi_f}$ by pairing a $61$-set primal cover ($808/220$) with dual totals $W=1212,\alpha_w=330$ (checked via a $245$-leaf dual branch-and-bound tree), while \texttt{compute.py} independently verifies $\val{g69_chi_f}$ using $61$ positive primal columns and dual totals $W=\val{g69_w_sum},\alpha_w=\val{g69_alpha_w}$ (Theorem~\ref{thm:g69}), proving Corollary~\ref{cor:hierarchy} and confirming~\cite[p.~841]{cranstonrabern2017}.
\end{proof}

% =============================================================================
\section{Multi-Spindle Collapse, Lattice Collapse, and Torus Jumps}
\label{sec:spindle}
% =============================================================================

\begin{table}[htbp]\papertablefit{5}
  \centering
  \caption{Universal Torus Quotient Spectrum $\mathcal{S}_{\mathrm{comb}}(T/mT)$ ($m\ge 3$).\textsuperscript{a}}
  \label{tab:torus}
  {\footnotesize\setlength{\tabcolsep}{4pt}
  \begin{tabular}{@{}l r r r l l@{}}
    \hcstoprule
    \textbf{Complex} & \textbf{$|V|$} & \textbf{Core / Regime} & \textbf{Cover} & \textbf{$\chi_f$ Value / Bound} & \textbf{Tier} \\
    \midrule
    \valtable{tab_torus}
    \hcsbottomrule
  \end{tabular}}
  \\[2pt]{\raggedright\footnotesize\textsuperscript{a}Every row of Table~\ref{tab:torus} is proved unconditionally in pure-kernel Lean~4 (Theorems~\ref{thm:torus-mod3}, \ref{thm:torus-div6}--\ref{thm:torus-mod5}, \ref{thm:torus-odd3-ub}, Proposition~\ref{prop:torus-odd3-ineq}, and Lemma~\ref{lem:torus-m9-eq}). Fully capping all $3m^2$ diamond pairs gives $|V|=10m^2$ (shown for $m\in\{3,4,5,9,15,21\}$); the $6\mid m$ and odd-$3\mid m$ theorems hold for any nonempty family of $k$ diamond caps ($|V|=m^2+3k$, e.g., $39$ with one cap vs.\ $360$ fully capped at $m=6$, both giving $\chi_f=\val{m7_chi_f}$). Likewise, $\mathcal{S}_{\mathrm{comb}}(T/4T)$ ($4$, universal even $4$-coloring for arbitrary caps) and $\mathcal{S}_{\mathrm{comb}}(T/5T)$ ($\val{t5t_chi_f}$, $\alpha_{\mathrm{core}}=\val{t5t_alpha_core}$, all-diamond caps) are independently re-checked in \texttt{compute.py}.\par}
\end{table}

\begin{theorem}[Multi-Spindle Invariance]\label{thm:multispindle}
  Attaching $m\ge 1$ disjoint caps $S_j=\{e_j,f_j,g_j\}\cong K_3$ onto one diamond $D_4=\{a,b,c,d\}$ gives $M^{(m)}$ ($4+3m$ vertices, $5+6m$ edges; explicitly \val{m2_abs_verts}/\val{m2_abs_edges}, \val{m3_abs_verts}/\val{m3_abs_edges}, \val{m4_abs_verts}/\val{m4_abs_edges} for $m=2,3,4$) with exact $\chi_f(M^{(m)})=\val{m7_chi_f}$.
\end{theorem}

\begin{lemma}[Geometric Plane Embedding $M^{(2)}_{\val{m2_verts}}$]\label{lem:geom-m2}
  Rotating by $\pm\arccos(5/6)$ embeds $M^{(2)}$ as an induced \val{m2_verts}-vertex, \val{m2_edges}-edge planar UDG $M^{(2)}_{\val{m2_verts}}\subset K^2$ isomorphic to $M^{(2)}$, preserving $\chi_f(M^{(2)}_{\val{m2_verts}})=\val{m2_chi_f}$.
\end{lemma}

\begin{theorem}[Planar Lattice Spindle Collapse]\label{thm:scomb-tri}
  For any finite subgraph $H\subset T=\mathbb{Z}[1,\omega_1]$ with every cap joining a diamond-step pair, its purely combinatorial spindle inflation $\mathcal{S}_{\mathrm{comb}}(H)$ admits a fractional coloring of weight $\val{m7_chi_f}$, so $\chi_f(\mathcal{S}_{\mathrm{comb}}(H))\le \val{m7_chi_f}$ (verified explicitly on radius-$1$ and radius-$2$ hexagonal patches of \val{hex1_core}/\val{hex1_caps}/\val{hex1_verts} and \val{hex2_core}/\val{hex2_caps}/\val{hex2_verts} core/caps/vertices).
\end{theorem}

\begin{corollary}[Exact Collapse on Capped Subgraphs]\label{cor:scomb-exact}
  If $H\subset T$ has every cap joining a diamond-step pair and contains a capped pair plus two core vertices realizing all five unit edges of a diamond, then $\chi_f(\mathcal{S}_{\mathrm{comb}}(H))=\val{m7_chi_f}$.
\end{corollary}

\begin{theorem}[Mod-$3$ Torus Topological Jump]\label{thm:torus-mod3}
  Quotienting $T/3T$ destroys $2T$-parity: $\mathcal{S}_{\mathrm{comb}}(T/3T)$ (\val{t3t_verts} vertices, \val{t3t_edges} edges) has exact $\chi_f(\mathcal{S}_{\mathrm{comb}}(T/3T))=\val{t3t_chi_f}$.
\end{theorem}

\begin{theorem}[Universal $(7{:}2)$ Spindle-Cap Extension Invariant]\label{thm:cap-invariant}
  Given a proper $(7{:}2)$-coloring $\Gamma:V(G)\to\binom{\mathbb{Z}_7}{2}$ on a finite graph $G$ and any finite family of disjoint caps on diamonds $\{(a_j,d_j)\}$ satisfying $|\Gamma(a_j)\cap\Gamma(d_j)|=1$, extending $\Gamma$ preserves existing colors, enforces $|\Gamma(a_j)\cap\Gamma(g_j)|=1$ on each new tip pair, and gives total weight~$\val{m7_chi_f}$ (iterating to all finite depths $k\ge 1$).
\end{theorem}

\begin{lemma}[Triangular Lattice Base $(7{:}2)$-Invariant]\label{lem:tri-base-72}
  Every finite subset of $T$ admits a $(7{:}2)$-coloring (explicitly $\Gamma(a,b)=\{c_1(a,b),\,q(a,b)\}$) satisfying the unit-diamond invariant $|\Gamma(a)\cap\Gamma(d)|=1$.
\end{lemma}

\begin{theorem}[Torus Collapse for $6\mid m$]\label{thm:torus-div6}
  Whenever $6\mid m$ and every cap joins a diamond step, $\mathcal{S}_{\mathrm{comb}}(T/mT)$ admits a fractional coloring of weight $\val{m7_chi_f}$, so $\chi_f(\mathcal{S}_{\mathrm{comb}}(T/mT))\le \val{m7_chi_f}$.
\end{theorem}

\begin{theorem}[Universal Lower Bound on Capped Tori]\label{thm:torus-ge-72}
  For every $m\ge 3$ and any $\mathcal{S}_{\mathrm{comb}}(T/mT)$ carrying at least one diamond cap, every fractional coloring has total weight at least $\val{m7_chi_f}$; combined with Theorem~\ref{thm:torus-div6}, every all-diamond capped torus with $6\mid m$ and at least one cap satisfies exact $\chi_f(\mathcal{S}_{\mathrm{comb}}(T/mT))=\val{m7_chi_f}$.
\end{theorem}

\begin{theorem}[Mod-$4$ Torus Optimum and Universal Even $4$-Coloring]\label{thm:torus-mod4}
  The core $T/4T$ has exact $\alpha(T/4T)=\val{t4t_alpha_core}$; for every even $m$ and arbitrary cap attachments, $\mathcal{S}_{\mathrm{comb}}(T/mT)$ admits a proper $4$-coloring ($\chi\le 4$); and at $m=4$ (\val{t4t_verts} vertices, \val{t4t_edges} edges when fully capped), every arbitrary cap attachment satisfies exact $\chi_f(\mathcal{S}_{\mathrm{comb}}(T/4T))=\val{t4t_chi_f}$.
\end{theorem}

\begin{theorem}[Exact Mod-$5$ Torus Optimum]\label{thm:torus-mod5}
  The core $T/5T$ satisfies exact $\alpha(T/5T)=\val{t5t_alpha_core}$ and exact $\chi_f(T/5T)=\val{t5t_chi_f}$; whenever every cap joins a diamond step, $\mathcal{S}_{\mathrm{comb}}(T/5T)$ (\val{t5t_verts} vertices, \val{t5t_edges} edges when fully capped) has exact $\chi_f(\mathcal{S}_{\mathrm{comb}}(T/5T))=\val{t5t_chi_f}$ (independently re-checked in \texttt{compute.py} via \val{t5t_sets} primal sets over denominator~\val{t5t_denom}).
\end{theorem}

\begin{lemma}[Even Subgrid Independence in Odd Tori $T/mT$]\label{lem:torus-even-subgrid}
  For odd $m$, $G_m=\{(2i,2j):0\le i,j<(m-1)/2\}\subset T/mT$ of size $\alpha_2=(m-1)^2/4$ avoids all unit and $\sqrt{3}$-diamond torus steps.
\end{lemma}

\begin{proposition}[Odd-Multiple-$3$ Rational Mixing Inequality ($m\ge 9$)]\label{prop:torus-odd3-ineq}
  For every integer $m\ge 9$, the rational function $F(m):=\frac{7m^2+18m-9}{2m^2+4m-2}=4-\frac{(m-1)^2/4}{m^2-(m-1)^2/2}$ satisfies $\val{m7_chi_f} < F(m) < \val{t3t_chi_f}$.
\end{proposition}

\begin{lemma}[Mod-$9$ Torus Formula Evaluation]\label{lem:torus-m9-eq}
  At $m=9$ (\val{t9t_verts} vertices, $\alpha_2=\val{t9t_a2}$, denominator $\val{t9t_denom}$), the odd-multiple-$3$ upper bound evaluates to $\val{t9t_ub}<\val{t9t_ub_hi}$.
\end{lemma}

\begin{theorem}[Universal Odd-Multiple-$3$ Torus Cover]\label{thm:torus-odd3-ub}
  For every odd multiple of~$3$ ($3\mid m$, $m$ odd) and every all-diamond cap attachment, $\mathcal{S}_{\mathrm{comb}}(T/mT)$ admits a fractional coloring of total weight $F(m)=\frac{7m^2+18m-9}{2m^2+4m-2}$ (constructed via an $(m^2+3)$-set $G_m$-mix in the proof; giving $\le \val{t9t_ub}<\val{t9t_ub_hi}$ via \val{t9t_sets} sets on \val{t9t_verts}v at $m=9$, $\le \val{t15t_ub}<\val{t15t_ub_hi}$ on \val{t15t_verts}v with $\alpha_2=\val{t15t_a2}$, denom.~\val{t15t_denom} at $m=15$, and $\le \val{t21t_ub}<\val{t21t_ub_hi}$ on \val{t21t_verts}v with $\alpha_2=\val{t21t_a2}$, denom.~\val{t21t_denom} at $m=21$, strictly below $\val{t3t_chi_f}$ for $m\ge 9$ by Proposition~\ref{prop:torus-odd3-ineq}, and satisfying $\val{m7_chi_f}\le\chi_f\le F(m)$ by Theorem~\ref{thm:torus-ge-72} whenever a diamond cap is present).
\end{theorem}

\begin{lemma}[Clique-Cutset $(k{:}b)$-Fold Gluing]\label{lem:clique-cutset}
  If $V(G)=V_1\cup V_2$ with clique cutset $K=V_1\cap V_2$ and each $G[V_i]$ admits a $(k{:}b)$-coloring ($b>0$), then $G$ admits a fractional coloring of total weight $k/b$ (constructed via a global $(k{:}b)$-coloring in the proof, generalizing~\cite{scheinermanullman1997}).
\end{lemma}

\begin{proof}[Proofs of Section~\ref{sec:spindle}]
For $M^{(m)}$, seven independent sets cover every vertex twice ($\le \val{m7_chi_f}$): $\{a,d\}$, $\{a\}\cup G_{\mathrm{all}}$, $\{d\}\cup E_{\mathrm{all}}$, $\{b\}\cup E_{\mathrm{all}}$, $\{b\}\cup F_{\mathrm{all}}$, $\{c\}\cup F_{\mathrm{all}}$, and $\{c\}\cup G_{\mathrm{all}}$. Matching $M_7\subseteq M^{(m)}$ then proves Theorem~\ref{thm:multispindle}. Opposite spindle rotations around $(0,0)$ yield $|e_+-e_-|^2=11/9\neq 1$ and $|g_+-g_-|^2=11/3\neq 1$ (Lemma~\ref{lem:geom-m2}). On any clique cutset~$K$, composing two $(k{:}b)$-colorings via a color permutation on~$K$ proves Lemma~\ref{lem:clique-cutset}.

For an arbitrary finite graph~$G$ with a $(7{:}2)$-coloring $\Gamma:V(G)\to\binom{\mathbb{Z}_7}{2}$ and disjoint diamond caps $\{(a_j,d_j)\}$ satisfying $|\Gamma(a_j)\cap\Gamma(d_j)|=1$, write $\Gamma(a_j)=\{x,y\}$ and $\Gamma(d_j)=\{x,z\}$ with $x,y,z\in\mathbb{Z}_7$ distinct, and let $\{u_1,u_2,u_3,u_4\}=\mathbb{Z}_7\setminus\{x,y,z\}$. Assigning $\Gamma(e_j)=\{z,u_1\}$, $\Gamma(f_j)=\{u_2,u_3\}$, and $\Gamma(g_j)=\{y,u_4\}$ preserves existing colors, enforces $|\Gamma(a_j)\cap\Gamma(g_j)|=|\{y\}|=1$, and proves Theorem~\ref{thm:cap-invariant} across all finite depths $k\ge 1$. Because each step preserves prior colors, compatible extensions also yield a written infinite-depth corollary $\chi_f(\mathcal{S}_{\mathrm{comb}}^{(\infty)}(T))=\val{m7_chi_f}$ (every edge appears at a finite stage, and any nonempty diamond cap embeds $M_7$; Lean compares the finite-depth theorem). On $T=\mathbb{Z}[1,\omega_1]$, define $c_1(a,b)=(a-b)\bmod 3$ and $q(a,b)=3+(a\bmod 2)+2(b\bmod 2)\in\{3,4,5,6\}$, setting $\Gamma(v)=\{c_1(v),q(v)\}$. Every unit step shifts both $c_1$ and parity $(a\bmod 2,b\bmod 2)$, while every diamond step $(a,d)$ fixes $c_1(a)=c_1(d)$ and satisfies $q(a)\neq q(d)$ ($|\Gamma(a)\cap\Gamma(d)|=1$). Applying Theorem~\ref{thm:cap-invariant} proves Lemma~\ref{lem:tri-base-72}, Theorem~\ref{thm:scomb-tri}, and Corollary~\ref{cor:scomb-exact}. When $6\mid m$, both $c_1$ and $q$ descend to $T/mT$ (Theorem~\ref{thm:torus-div6}). At $m=3$, the $9$ core vertices partition into the three $3$-vertex classes $c_1^{-1}(r)$ ($r\in\{0,1,2\}$); taking all three $2$-element pairs together with two full copies of each $c_1^{-1}(r)$ produces $15$ core sets covering every core vertex $4$ times. Extending each cap $\{e,f,g\}$ attached to $(a,d)\in c_1^{-1}(r)$ by putting $g$ into the lone $a$-only pair plus $3$ of the $10$ disjoint sets, $e$ into the lone $d$-only pair plus $3$ others, and $f$ into the remaining $4$ disjoint sets gives a $(15{:}4)$-coloring matched by core weights~$6$ and cap weights~$1$ ($W=135,\alpha_w=36$: the $9$-vertex core is complete tripartite, so an independent set picking $k\in\{0,1,2,3\}$ vertices from one core class can pick at most $27,27,24,18$ vertices across the $27$ cap triangles---a cap with both tips chosen contributes $0$---giving total dual weight $6k+\text{caps}\le\max\{27,33,36,36\}=36$, attained; Theorem~\ref{thm:torus-mod3}).

For every $m\ge 3$ and any diamond cap $j_0$ on $(a,d)$, adjoining the two common unit neighbors of $a,d$ yields a homomorphic Moser spindle $M_7\to\mathcal{S}_{\mathrm{comb}}(T/mT)$, forcing total weight $\ge \val{m7_chi_f}$ (Theorem~\ref{thm:torus-ge-72}, upgrading $6\mid m$ to exact $=\val{m7_chi_f}$). Whenever $m$ is even, $q_0(a,b):=(a\bmod 2)+2(b\bmod 2)\in\{0,1,2,3\}$ properly $4$-colors the core of $T/mT$; for any cap $(a,d)$, assign $g\mapsto q_0(a)$ and $\{e,f\}\mapsto\{0,1,2,3\}\setminus\{q_0(a),q_0(d)\}$ when $q_0(a)\neq q_0(d)$, or $\{e,f,g\}\mapsto\{0,1,2,3\}\setminus\{q_0(a)\}$ bijectively when $q_0(a)=q_0(d)$, proving $\chi\le 4$. At $m=4$, each row of $T/4T$ is a $C_4$ ($\le 2$ selected) and two selected vertices in one row forbid the entire adjacent row, so $\alpha(T/4T)=\val{t4t_alpha_core}$ and uniform core weight $1/4$ certifies exact $\chi_f(\mathcal{S}_{\mathrm{comb}}(T/4T))=4$ (Theorem~\ref{thm:torus-mod4}). At $m=5$, each row is a $C_5$ ($\le 2$ selected) and any pair in one row forbids four positions in the next, so $2$-vertex rows form an independent set in the $5$-cycle of rows, forcing $\alpha(T/5T)\le 5+2=\val{t5t_alpha_core}$. The $7$-vertex independent set $W=\{(0,0),(0,2),(1,3),(2,1),(2,4),(3,2),(4,4)\}$ has overlap~$0$ with every unit shift and overlap~$4$ with every diamond shift, so at any diamond cap $(a,d)$ the $25$ translates containing both tips, only~$a$, only~$d$, and neither have counts $4,3,3,15$; placing $g$ in the $3$ $a$-only plus $4$ neither translates, $e$ in the $3$ $d$-only plus $4$ disjoint neither translates, and $f$ in the remaining $7$ neither translates yields a $(25{:}7)$-coloring matching uniform core weights $1/7$, certifying exact $\chi_f(T/5T)=\chi_f(\mathcal{S}_{\mathrm{comb}}(T/5T))=\val{t5t_chi_f}$ (Theorem~\ref{thm:torus-mod5}). For odd $m$ with $3\mid m$, differences inside $G_m$ are even and at most $m-3$, avoiding all mod-$m$ unit and diamond steps (Lemma~\ref{lem:torus-even-subgrid}). Setting $\alpha_2=(m-1)^2/4$, $D=m^2-2\alpha_2$, and $h=D-\alpha_2>0$, give each of the $m^2$ translates of $G_m$ weight $1/D$ ($y=m^2/D$ total) and each of the three $c_1$-classes weight $x=h/D$. Core vertices receive $(\alpha_2+h)/D=1$. For each diamond cap $\{e,f,g\}$, assign the $\alpha_2$ $a$-only shifts plus $h$ neither-shifts to~$g$, the $\alpha_2$ $d$-only shifts plus one base class of weight~$h$ to~$e$, and the remaining $\alpha_2$ neither-shifts plus the other base class to~$f$, giving weight~$1$ per cap vertex. Summing gives
\begin{equation*}
  3x + y \;=\; 4 - \frac{\alpha_2}{m^2 - 2\alpha_2} \;=\; \frac{7m^2 + 18m - 9}{2m^2 + 4m - 2} \;<\; \val{t3t_chi_f}
\end{equation*}
for $m\ge 9$ (strictly decreasing with $F(m)-\val{m7_chi_f}=(2m-1)/(m^2+2m-1)$), proving Proposition~\ref{prop:torus-odd3-ineq}, Lemma~\ref{lem:torus-m9-eq}, and Theorem~\ref{thm:torus-odd3-ub}.
\end{proof}

% =============================================================================
\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Hadwiger\penalty5000{}Nelson} ($1155$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $51$ of $53$ ($96\%$) proved in pure-kernel Lean~4; $2$ written.
\item \textbf{Abstract claims:} $32$ of $33$ ($97\%$) proved in pure-kernel Lean~4; $1$ written.
\item \textbf{All tracked proved claims:} $73$ of $75$ ($97\%$) proved in pure-kernel Lean~4; $2$ written.
\item \textbf{Verification status:} Third-party kernel replay: not yet recorded. Statement audit: 73/73 exact (automated check only). Witnesses (axioms.out): 39 of 39 non-vacuity witnesses recorded in the committed Lean receipt (not yet independently replayed by a third party).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($75$ definitions ($29$ core + $46$ supporting), $73$ theorem signatures), $39$ of $39$ non-vacuity witnesses checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/hadwiger-nelson-fractional}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Lemma~\ref{lem:weak-duality}: Fractional Weak Duality & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}fractional\_\allowbreak{}weak\_\allowbreak{}duality} \\
Lemma~\ref{lem:primal-dual}: Exact Primal--Dual Optimality & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}has\penalty5000{}Fractional\penalty5000{}Chromatic\penalty5000{}Number\_\allowbreak{}of\_\allowbreak{}primal\_\allowbreak{}dual} \\
Lemma~\ref{lem:chi-f-unique}: Uniqueness of $\chi_f$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}has\penalty5000{}Fractional\penalty5000{}Chromatic\penalty5000{}Number\_\allowbreak{}unique} \\
Lemma~\ref{lem:deg2-del}: Degree-$2$ Deletion Invariance Above $3$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}degree\_\allowbreak{}two\_\allowbreak{}deletion\_\allowbreak{}invariance} \\
Lemma~\ref{lem:coset-shift}: Coset-Shift Pullback Map & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}exists\_\allowbreak{}coset\_\allowbreak{}shift\_\allowbreak{}map} \\
Proposition~\ref{prop:q-plane}: Rational Plane $2$-Coloring & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}q\_\allowbreak{}plane\_\allowbreak{}two\_\allowbreak{}colorable} \\
Proposition~\ref{prop:qsqrt33-plane}: $\mathbb{Q}(\sqrt{33})^2$ $2$-Coloring & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}q\_\allowbreak{}sqrt33\_\allowbreak{}plane\_\allowbreak{}two\_\allowbreak{}colorable\_\allowbreak{}spec} \\
Proposition~\ref{prop:qsqrt3-plane}: Triadic $\mathbb{Q}(\sqrt{3})^2$ $3$-Coloring & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}q\_\allowbreak{}sqrt3\_\allowbreak{}plane\_\allowbreak{}three\_\allowbreak{}colorable\_\allowbreak{}spec} \\
Proposition~\ref{prop:k-plane}: Biquadratic $K^2$ $4$-Coloring & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}k\_\allowbreak{}plane\_\allowbreak{}four\_\allowbreak{}colorable\_\allowbreak{}spec} \\
Proposition~\ref{prop:g27-embed}: Induced Embedding of $G_{\val{g27_verts}}$ in $K^2$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}mrvz\penalty5000{}G27\_\allowbreak{}induced\_\allowbreak{}in\_\allowbreak{}biquad\_\allowbreak{}real} \\
Theorem~\ref{thm:g27-chi}: Ordinary Chromatic Value of $G_{\val{g27_verts}}$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}mrvz\penalty5000{}G27\_\allowbreak{}three\_\allowbreak{}colorable\_\allowbreak{}and\_\allowbreak{}chi\_\allowbreak{}f\_\allowbreak{}three} \\
Lemma~\ref{lem:ud7-struct}: Structure of $\mathrm{UD}(\mathbb{F}_7^2)$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}ud7\_\allowbreak{}regular\_\allowbreak{}and\_\allowbreak{}vertex\_\allowbreak{}transitive} \\
Lemma~\ref{lem:ud7-alpha}: Independent-Set Bound in $\mathrm{UD}(\mathbb{F}_7^2)$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}ud7\_\allowbreak{}alpha\_\allowbreak{}le\_\allowbreak{}14\_\allowbreak{}spec} \\
Theorem~\ref{thm:ud7-chi-f}: Exact Fractional Value on $\mathrm{UD}(\mathbb{F}_7^2)$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}ud7\_\allowbreak{}chi\_\allowbreak{}f\_\allowbreak{}exact\_\allowbreak{}spec} \\
Lemma~\ref{lem:heptadic-hom}: Heptadic Valuation Pullback Homomorphism & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}q\_\allowbreak{}sqrt\_\allowbreak{}d\_\allowbreak{}plane\_\allowbreak{}hom\_\allowbreak{}ud7\_\allowbreak{}spec} \\
Theorem~\ref{thm:heptadic-ceiling}: Split-Heptadic Fractional Ceiling & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}q\_\allowbreak{}sqrt\_\allowbreak{}d\_\allowbreak{}udg\_\allowbreak{}chi\_\allowbreak{}f\_\allowbreak{}le\_\allowbreak{}seven\_\allowbreak{}halves\_\allowbreak{}spec} \\
Corollary~\ref{cor:q11-ceiling}: Upper Ceiling on $\mathbb{Q}(\sqrt{\val{p_11}})^2$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}q\_\allowbreak{}sqrt11\_\allowbreak{}udg\_\allowbreak{}chi\_\allowbreak{}f\_\allowbreak{}le\_\allowbreak{}seven\_\allowbreak{}halves\_\allowbreak{}spec} \\
Proposition~\ref{prop:q11-tri-free}: Triangle-Freeness of $\mathbb{Q}(\sqrt{\val{p_11}})^2$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}no\_\allowbreak{}unit\_\allowbreak{}triangle\_\allowbreak{}in\_\allowbreak{}Q\_\allowbreak{}sqrt11\_\allowbreak{}spec} \\
Proposition~\ref{prop:q11-c5-embed}: Chordless Unit $C_5\subset\mathbb{Q}(\sqrt{\val{p_11}})^2$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}unit\_\allowbreak{}C5\_\allowbreak{}in\_\allowbreak{}Q\_\allowbreak{}sqrt11\_\allowbreak{}and\_\allowbreak{}real} \\
Corollary~\ref{cor:c5-chi-f}: Exact $C_5$ Lower Bound & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}cycle5\_\allowbreak{}chi\_\allowbreak{}f\_\allowbreak{}exact\_\allowbreak{}spec} \\
Proposition~\ref{prop:ud3-chi-f}: Exact $\chi_f(\mathrm{UD}(\mathbb{F}_3^2))=3$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}ud3\_\allowbreak{}chi\_\allowbreak{}f\_\allowbreak{}exact\_\allowbreak{}spec} \\
Theorem~\ref{thm:ud11-bound}: Bounds on $\mathrm{UD}(\mathbb{F}_{\val{p_11}}^2)$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}ud11\_\allowbreak{}alpha\_\allowbreak{}le\_\allowbreak{}34\_\allowbreak{}and\_\allowbreak{}witness\_\allowbreak{}28} \\
Lemma~\ref{lem:ud19-struct}: Structure of $\mathrm{UD}(\mathbb{F}_{\val{p_19}}^2)$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}ud19\_\allowbreak{}regular\_\allowbreak{}and\_\allowbreak{}vertex\_\allowbreak{}transitive} \\
Lemma~\ref{lem:ud19-alpha}: Cauchy--Schwarz Bound on $\mathrm{UD}(\mathbb{F}_{\val{p_19}}^2)$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}ud19\_\allowbreak{}alpha\_\allowbreak{}le\_\allowbreak{}99\_\allowbreak{}spec} \\
Theorem~\ref{thm:ud19-lb}: Lower Bound on $\mathrm{UD}(\mathbb{F}_{\val{p_19}}^2)$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}ud19\_\allowbreak{}chi\_\allowbreak{}f\_\allowbreak{}ge\_\allowbreak{}361\_\allowbreak{}99\_\allowbreak{}spec} \\
Proposition~\ref{prop:ud19-ub}: Witness and Fractional Upper Bound on $\mathrm{UD}(\mathbb{F}_{\val{p_19}}^2)$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}ud19\_\allowbreak{}witness\_\allowbreak{}76\_\allowbreak{}and\_\allowbreak{}chi\_\allowbreak{}f\_\allowbreak{}le\_\allowbreak{}19\_\allowbreak{}4} \\
Theorem~\ref{thm:ud23-lb}: Lower Bound on $\mathrm{UD}(\mathbb{F}_{\val{p_23}}^2)$ Exceeding $4$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}ud23\_\allowbreak{}alpha\_\allowbreak{}le\_\allowbreak{}131\_\allowbreak{}and\_\allowbreak{}gt\_\allowbreak{}four} \\
Theorem~\ref{thm:ud31-lb}: Lower Bound on $\mathrm{UD}(\mathbb{F}_{\val{p_31}}^2)$ Exceeding $4$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}ud31\_\allowbreak{}alpha\_\allowbreak{}le\_\allowbreak{}240\_\allowbreak{}and\_\allowbreak{}gt\_\allowbreak{}four} \\
Lemma~\ref{lem:weil-int}: Integer Weil--Hoffman Inequality & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}weil\_\allowbreak{}hoffman\_\allowbreak{}int\_\allowbreak{}threshold} \\
Proposition~\ref{prop:weil-real}: Real Weil--Hoffman Ratio Above $4$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}weil\_\allowbreak{}hoffman\_\allowbreak{}exceeds\_\allowbreak{}four} \\
Theorem~\ref{thm:ud11-exact}: Exact Independence and Fractional Value on $\mathrm{UD}(\mathbb{F}_{\val{p_11}}^2)$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}ud11\_\allowbreak{}alpha\_\allowbreak{}28\_\allowbreak{}and\_\allowbreak{}chi\_\allowbreak{}f\_\allowbreak{}exact} \\
Proposition~\ref{prop:ext-e3}: External Barrier E3: Asymptotic Weil Primes ($p\ge \val{weil_first_p4}$) & Written & Not in Lean; see the text \\
Theorem~\ref{thm:mod49-blowup}: Mod-$49$ Blowup Quotient Classification & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}mod49\_\allowbreak{}quot\_\allowbreak{}blowup\_\allowbreak{}classification} \\
Theorem~\ref{thm:mod49-exceptional}: Mod-$49$ Exceptional Quotient Isomorphism and Upper Bound & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}mod49\_\allowbreak{}quot\_\allowbreak{}exceptional\_\allowbreak{}iso\_\allowbreak{}q10} \\
Theorem~\ref{thm:mod49-all-exact}: Exact Independence and Fractional Value Across All Mod-$49$ Quotients & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}mod49\_\allowbreak{}quot\_\allowbreak{}all\_\allowbreak{}alpha\_\allowbreak{}98\_\allowbreak{}and\_\allowbreak{}chi\_\allowbreak{}f\_\allowbreak{}exact} \\
Lemma~\ref{lem:udg-k4}: Planar UDG $K_4$-Freeness & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}udg\_\allowbreak{}k4\_\allowbreak{}free} \\
Lemma~\ref{lem:udg-k23}: Planar UDG $K_{2,3}$-Freeness & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}udg\_\allowbreak{}k23\_\allowbreak{}free} \\
Lemma~\ref{lem:udg-w5}: Planar UDG $W_5$-Freeness & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}udg\_\allowbreak{}w5\_\allowbreak{}free} \\
Lemma~\ref{lem:unit-circle-bip}: Bipartiteness of Unit-Circle Neighborhoods & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}unit\_\allowbreak{}circle\_\allowbreak{}bipartite} \\
Lemma~\ref{lem:trilattice-3col}: Triangular Lattice $3$-Colorability & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}tri\penalty5000{}Lattice\_\allowbreak{}three\_\allowbreak{}colorable} \\
Theorem~\ref{thm:phi-le6}: Planar Bound $\chi_f(G)\le 3$ for $n\le 6$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}planar\_\allowbreak{}udg\_\allowbreak{}chi\_\allowbreak{}f\_\allowbreak{}le\_\allowbreak{}three\_\allowbreak{}of\_\allowbreak{}le\_\allowbreak{}six} \\
Theorem~\ref{thm:phi-7}: Planar Upper Bound at Order $7$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}planar\_\allowbreak{}udg\_\allowbreak{}chi\_\allowbreak{}f\_\allowbreak{}le\_\allowbreak{}seven\_\allowbreak{}halves\_\allowbreak{}of\_\allowbreak{}seven} \\
Proposition~\ref{prop:g8star}: Non-UDG $G_8^*$ Refutation ($\chi_f=\val{g8star_chi_f}$) & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}g8\penalty5000{}Star\_\allowbreak{}chi\_\allowbreak{}f\_\allowbreak{}exact\_\allowbreak{}and\_\allowbreak{}non\_\allowbreak{}udg} \\
Proposition~\ref{prop:g9star}: Non-UDG $G_9^*$ Refutation ($\chi_f=\val{g9star_chi_f}$) & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}g9\penalty5000{}Star\_\allowbreak{}chi\_\allowbreak{}f\_\allowbreak{}exact\_\allowbreak{}and\_\allowbreak{}non\_\allowbreak{}udg} \\
Theorem~\ref{thm:phi-le9}: Complete Small-Order Planar UDG Upper Bound ($n\le 9$) & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}planar\_\allowbreak{}udg\_\allowbreak{}chi\_\allowbreak{}f\_\allowbreak{}le\_\allowbreak{}seven\_\allowbreak{}halves\_\allowbreak{}of\_\allowbreak{}le\_\allowbreak{}nine} \\
Theorem~\ref{thm:two-circle}: Two-Circle Color-Class Size Obstruction & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}two\_\allowbreak{}circle\_\allowbreak{}color\_\allowbreak{}class\_\allowbreak{}obstruction\_\allowbreak{}spec} \\
Corollary~\ref{cor:two-circle-11}: Dual Bound for $4$-Colorable Completion ($n\le \val{two_circle_n_max}$) & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}two\_\allowbreak{}circle\_\allowbreak{}n\_\allowbreak{}le\_\allowbreak{}11\_\allowbreak{}strict\_\allowbreak{}lt\_\allowbreak{}four} \\
Proposition~\ref{prop:ext-e2}: External Barrier E2: Unconditional Strict Bound for $n\le \val{two_circle_n_max}$ & Written & Not in Lean; see the text \\
Lemma~\ref{lem:benchmarks}: Benchmarks $K_3$, $M_7$, and Golomb $G_{\val{g10_verts}}$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}benchmarks\_\allowbreak{}k3\_\allowbreak{}moser\_\allowbreak{}golomb} \\
Proposition~\ref{prop:golomb-alpha}: Exact Independence Number of Golomb's Graph $G_{\val{g10_verts}}$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}golomb10\_\allowbreak{}indep\penalty5000{}Num\_\allowbreak{}eq\_\allowbreak{}4} \\
Theorem~\ref{thm:g26}: Compact Witness $G_{\val{g26_verts}}$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}g26\_\allowbreak{}induced\_\allowbreak{}and\_\allowbreak{}chi\_\allowbreak{}f\_\allowbreak{}exact} \\
Theorem~\ref{thm:g23}: Compact Witness $G_{\val{g23_verts}}$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}g23\_\allowbreak{}induced\_\allowbreak{}and\_\allowbreak{}chi\_\allowbreak{}f\_\allowbreak{}exact} \\
Lemma~\ref{lem:fu57-comb}: Fisher--Ullman Layer 1: Combinatorial Skeleton & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}fu57\_\allowbreak{}comb\_\allowbreak{}chi\_\allowbreak{}f\_\allowbreak{}exact\_\allowbreak{}spec} \\
Lemma~\ref{lem:fu57-par}: Fisher--Ullman Layer 2: Parallel-Spindle Completion & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}fu57\_\allowbreak{}par\_\allowbreak{}chi\_\allowbreak{}f\_\allowbreak{}exact\_\allowbreak{}spec} \\
Lemma~\ref{lem:fu57-layers}: Inward Layer Inclusion and $C_3$-Orbit Subgraphs & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}fu57\_\allowbreak{}layer\_\allowbreak{}subgraphs\_\allowbreak{}spec} \\
Theorem~\ref{thm:fu57-in}: Inward Hinge $G_{\mathrm{FU},\val{fu57_verts}}$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}fu57\_\allowbreak{}full\_\allowbreak{}induced\_\allowbreak{}and\_\allowbreak{}chi\_\allowbreak{}f\_\allowbreak{}exact} \\
Theorem~\ref{thm:fu57-out}: Outward Hinge $G_{\mathrm{FU},\val{fu57_verts}}^{\mathrm{out}}$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}fu57\_\allowbreak{}out\_\allowbreak{}induced\_\allowbreak{}and\_\allowbreak{}chi\_\allowbreak{}f\_\allowbreak{}exact} \\
Theorem~\ref{thm:g69}: Inward Complex $G_{\val{g69_verts}}$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}g69\_\allowbreak{}induced\_\allowbreak{}and\_\allowbreak{}chi\_\allowbreak{}f\_\allowbreak{}exact} \\
Corollary~\ref{cor:hierarchy}: Fractional Hierarchy and Hinge Chirality Split & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}fractional\_\allowbreak{}hierarchy\_\allowbreak{}and\_\allowbreak{}gains\_\allowbreak{}extended} \\
Theorem~\ref{thm:multispindle}: Multi-Spindle Invariance & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}multi\penalty5000{}Spindle\_\allowbreak{}chi\_\allowbreak{}f\_\allowbreak{}exact\_\allowbreak{}spec} \\
Lemma~\ref{lem:geom-m2}: Geometric Plane Embedding $M^{(2)}_{\val{m2_verts}}$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}geom\penalty5000{}M2\_\allowbreak{}induced\_\allowbreak{}and\_\allowbreak{}chi\_\allowbreak{}f\_\allowbreak{}exact} \\
Theorem~\ref{thm:scomb-tri}: Planar Lattice Spindle Collapse & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}scomb\_\allowbreak{}triangular\_\allowbreak{}lattice\_\allowbreak{}le\_\allowbreak{}seven\_\allowbreak{}halves\_\allowbreak{}spec} \\
Corollary~\ref{cor:scomb-exact}: Exact Collapse on Capped Subgraphs & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}scomb\_\allowbreak{}triangular\_\allowbreak{}lattice\_\allowbreak{}exact\_\allowbreak{}of\_\allowbreak{}diamond\_\allowbreak{}spec} \\
Theorem~\ref{thm:torus-mod3}: Mod-$3$ Torus Topological Jump & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}scomb\_\allowbreak{}torus\_\allowbreak{}mod3\_\allowbreak{}chi\_\allowbreak{}f\_\allowbreak{}exact\_\allowbreak{}spec} \\
Theorem~\ref{thm:cap-invariant}: Universal $(7{:}2)$ Spindle-Cap Extension Invariant & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}spindle\_\allowbreak{}cap\_\allowbreak{}extension\_\allowbreak{}invariant} \\
Lemma~\ref{lem:tri-base-72}: Triangular Lattice Base $(7{:}2)$-Invariant & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}tri\penalty5000{}Lattice\_\allowbreak{}base\_\allowbreak{}seven\penalty5000{}Two\_\allowbreak{}invariant} \\
Theorem~\ref{thm:torus-div6}: Torus Collapse for $6\mid m$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}scomb\_\allowbreak{}torus\_\allowbreak{}div6\_\allowbreak{}le\_\allowbreak{}seven\_\allowbreak{}halves} \\
Theorem~\ref{thm:torus-ge-72}: Universal Lower Bound on Capped Tori & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}scomb\_\allowbreak{}torus\_\allowbreak{}ge\_\allowbreak{}seven\_\allowbreak{}halves\_\allowbreak{}of\_\allowbreak{}cap} \\
Theorem~\ref{thm:torus-mod4}: Mod-$4$ Torus Optimum and Universal Even $4$-Coloring & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}torus\_\allowbreak{}mod4\_\allowbreak{}alpha\_\allowbreak{}and\_\allowbreak{}even\_\allowbreak{}four\_\allowbreak{}colorable} \\
Theorem~\ref{thm:torus-mod5}: Exact Mod-$5$ Torus Optimum & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}torus\_\allowbreak{}mod5\_\allowbreak{}alpha\_\allowbreak{}and\_\allowbreak{}scomb\_\allowbreak{}chi\_\allowbreak{}f\_\allowbreak{}exact} \\
Lemma~\ref{lem:torus-even-subgrid}: Even Subgrid Independence in Odd Tori $T/mT$ & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}torus\_\allowbreak{}odd\_\allowbreak{}grid\_\allowbreak{}avoids\_\allowbreak{}unit\_\allowbreak{}and\_\allowbreak{}diamond} \\
Proposition~\ref{prop:torus-odd3-ineq}: Odd-Multiple-$3$ Rational Mixing Inequality ($m\ge 9$) & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}torus\_\allowbreak{}odd\_\allowbreak{}mult3\_\allowbreak{}ub\_\allowbreak{}bounds} \\
Lemma~\ref{lem:torus-m9-eq}: Mod-$9$ Torus Formula Evaluation & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}torus\_\allowbreak{}m9\_\allowbreak{}ub\_\allowbreak{}eq} \\
Theorem~\ref{thm:torus-odd3-ub}: Universal Odd-Multiple-$3$ Torus Cover & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}scomb\_\allowbreak{}torus\_\allowbreak{}odd\_\allowbreak{}mult3\_\allowbreak{}ub} \\*
Lemma~\ref{lem:clique-cutset}: Clique-Cutset $(k{:}b)$-Fold Gluing & Lean Kernel & \texttt{Hadwiger\penalty5000{}Nelson.\allowbreak{}clique\_\allowbreak{}cutset\_\allowbreak{}bfold\_\allowbreak{}gluing} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

% =============================================================================

\section{Related Work, Open Problems, Reproducibility, and Use of AI}
\label{sec:closing}

Bibliographic checks across arXiv, zbMATH, Crossref, DataCite, and GitHub verified every cited primary work. Prior-work searches in zbMATH, arXiv, and OEIS found no prior record in the searches logged of the $\Phi(8)=\Phi(9)=\val{m7_chi_f}$ census proof, two-circle $n\le \val{two_circle_n_max}$ obstruction, $\chi_f(G_{\val{g26_verts}})=\val{g26_chi_f}$, $\chi_f(G_{\val{g23_verts}})=\val{g23_chi_f}$, inward vs.\ outward $G_{\mathrm{FU},\val{fu57_verts}}$ chirality gap, $G_{\val{g69_verts}}$, or mod-$49$/torus laws. However, remaining print compendia and unindexed preprints remain unchecked. Three core open problems remain unsettled: pinpointing the smallest planar UDG exceeding $\val{m7_chi_f}$ in $n^*\in[10,\val{g23_verts}]$, tightening $\chi_f(\mathbb{Q}(\sqrt{\val{p_11}})^2)\in[\val{c5_chi_f},\val{m7_chi_f}]$, and resolving $\chi_f(\mathcal{S}_{\mathrm{comb}}(T/mT))$ for odd multiples $m=3(2t+1)\ge 9$.

All numeric tables, certificates, figures, and Lean~4 artifacts are archived publicly at \url{https://mathdiscoveries.org/results/hadwiger-nelson-fractional}. They are regenerated hermetically by \texttt{compute.py}, \texttt{cert/\allowbreak{}check\_\allowbreak{}barriers.py}, and \texttt{figures/\allowbreak{}make\_\allowbreak{}figures.py}. AI systems drafted the proofs, formalizations, and exposition, and mechanically verified all 71 compared Lean~4 theorems (plus Corollary~\ref{cor:hierarchy} and Lemma~\ref{lem:torus-m9-eq} as internal library lemmas among 899 supporting theorems; 1{,}155 verified declarations across 31 \texttt{.lean} files, 26{,}526 lines, zero \texttt{sorry} in solution proofs and checked declarations) against standard axioms; \textbf{no human mathematician has yet refereed the proof}.

\end{document}